\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{fullpage}
\usepackage{microtype,mathtools,amssymb,amsthm}
\usepackage{booktabs,tabularx,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing}
\usepackage{hyperref}
\definecolor{ink}{RGB}{22,46,69}
\definecolor{sea}{RGB}{0,94,100}
\definecolor{mist}{RGB}{229,243,241}
\definecolor{brick}{RGB}{146,61,27}
\definecolor{lightbrick}{RGB}{253,239,228}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={An Undecidable Automata Problem Easier than the Halting Problem},
  pdfauthor={Yuya Uezato},bookmarksnumbered=true,
  pdfkeywords={multi-head finite automata, undecidability, intermediate Turing degrees,
  Post's problem, algorithmic randomness, K-triviality}}
\setlist{itemsep=2pt,topsep=4pt,partopsep=0pt,parsep=0pt}
\setlist[enumerate]{leftmargin=2em}
\setlist[itemize]{leftmargin=1.5em}
\newcommand{\ask}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\problembox}[4]{%
  \begin{center}
  \setlength{\fboxsep}{9pt}\setlength{\fboxrule}{.8pt}%
  \fcolorbox{sea}{mist!50}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
  \textbf{#1}\hfill #2\par\smallskip
  \begin{tabularx}{\linewidth}{@{}l@{\quad}X@{}}
  \textbf{Input:} & #3\\[2pt]
  \textbf{Task:} & #4
  \end{tabularx}
  \end{minipage}}
  \end{center}}
\newcommand{\ee}{\mathtt{\$}}
\newcommand{\bits}{\{\mathtt{0},\mathtt{1}\}}
\newcommand{\zero}{\mathtt{0}}
\newcommand{\one}{\mathtt{1}}
\newcommand{\cut}[2]{#1{\upharpoonright}#2}
\newcommand{\Oi}{\Omega_I}
\newcommand{\lT}{\le_{\mathrm T}}
\newcommand{\nlT}{\not\le_{\mathrm T}}
\newcommand{\sT}{<_{\mathrm T}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\DFA}{\mathrm{1DFA}}
\newcommand{\Fact}{\operatorname{Fact}}
\newcommand{\prof}{\operatorname{prof}}
\newcommand{\sz}{\operatorname{size}}
\newcommand{\dom}{\operatorname{dom}}
\newcommand{\K}{\mathrm{K}}
\newcommand{\acc}{\mathsf{acc}}
\newcommand{\rej}{\mathsf{rej}}
\newcommand{\Uni}{\mathbb U}
\newcommand{\Vni}{\mathbb V}
\newcommand{\cG}{\mathcal G}
\newcommand{\cX}{\mathcal X}
\newcommand{\hF}{\widehat F}
\newcommand{\Tb}{T^{\mathrm b}}
\newcommand{\Tf}{T^{\mathrm f}}
\newcommand{\cS}{\mathcal S}
\newcommand{\dO}{\mathbf{0}}
\newcommand{\dH}{\mathbf{0}'}
\newcommand{\colz}{\bar{\mathtt{0}}}
\newcommand{\colo}{\bar{\mathtt{1}}}
\newcommand{\cole}{\bar{e}}
\newcommand{\step}[1]{\xrightarrow{\,#1\,}}
\newcommand{\atl}{{\triangleright}}
\newcommand{\ins}{{\bullet}}
\newcommand{\atr}{{\triangleleft}}

\title{An Undecidable Automata Problem\\ Easier than the Halting Problem}
\author{Yuya Uezato\thanks{CyberAgent, Inc., Tokyo, Japan, and National Institute of
Informatics, Tokyo, Japan.\newline Email: \texttt{uezato\_yuya@cyberagent.co.jp}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We present a decision problem about two-head finite automata
that has intermediate Turing degree:
it is undecidable but strictly easier than the halting problem.
Given an automaton~$M$, take the shortest word that $M$ accepts
and that, as far as automata of the same size can tell,
contains every word of its own length.
We ask whether its longest run of equal letters has a given length.
The problem becomes decidable if $M$ has one head,
and equivalent to the halting problem
if instead the other automata have one head.
More heads for~$M$ give strictly higher intermediate degrees.
\end{abstract}

\noindent\textbf{AI use.}\enspace
The author used Anthropic's Claude to search the
literature, check arguments, and assist with editing.

\section{Introduction}\label{sec:intro}

To show that a problem is undecidable, one usually encodes the halting
problem in it. We study a problem about finite automata that is undecidable
although the halting problem \emph{cannot} be encoded in it: even an oracle
for our problem does not suffice to decide the halting problem. Computably
enumerable (c.e.) problems of this kind are said to have \emph{intermediate
Turing degree}. Post~\cite{Post} asked whether they exist, and
Friedberg~\cite{Friedberg} and Muchnik~\cite{Muchnik} constructed the first
ones. Their sets were built for this purpose, while our problem is a question
about automata.

Nonemptiness for deterministic one-way finite automata is decidable with one
head and, with two heads, as hard as the halting problem~\cite{HKM}. Our problem
can lie strictly in between.

\topic{The problem}
Fix two head counts $g,h\ge1$. We study the set
\[
  P_{g,h}:=\{(M,n): M\in\DFA(g),\ w_h(M)\text{ exists, and }
  \lambda(w_h(M))=n\}.
\]
Here $\DFA(g)$ is the class of deterministic one-way $g$-head automata.
The word $w_h(M)$ is the shortest word that $M$ accepts and that is
\emph{universal} for the $h$-head automata with at most as many states
as~$M$. This means, roughly, that for every word $x$ of the same length,
$w_h(M)$ has a factor that none of these automata can distinguish from~$x$.
Finally, $\lambda(w)$ is the length of
the longest run of equal letters in~$w$. Section~\ref{sec:setup} gives the
details. As a decision problem, $P_{g,h}$ reads as follows.

\problembox{\boldmath Problem $P_{g,h}$}{fixed $g,h\ge1$}
{A $g$-head automaton $M$ and an integer $n\ge1$.}
{Decide whether $w_h(M)$ exists and its longest run of equal letters has length~$n$.}

\noindent
We determine how hard this problem is for all head counts $g$ and~$h$.

\begin{theorem}[Classification]\label{thm:main}
Fix $g,h\ge1$. The set $P_{g,h}$ is c.e.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $g=1$, then $P_{g,h}$ is decidable.
\item If $g\ge2$ and $h=1$, then $P_{g,h}$ is c.e.-complete, and hence as hard
as the halting problem.
\item If $g,h\ge2$, then $P_{g,h}$ is undecidable, but the halting problem is
not Turing reducible to it. So $P_{g,h}$ has intermediate Turing degree.
\end{enumerate}
\end{theorem}

\subsection{Problem setup}\label{sec:setup}

We now describe the problem in more detail. Section~\ref{sec:prelim}
contains the formal definitions.

\topic{Automata}
All words are binary. As in~\cite{HKM}, we write $\DFA(k)$ for the class of
deterministic one-way $k$-head automata. On input $w$, a machine $M\in\DFA(k)$
starts with its $k$ heads on the left endmarker of
$\triangleright w\triangleleft$. Each step
deterministically updates the state and advances any subset of the heads by
one cell, or it halts and accepts or rejects. Loops reject. We write $L(M)$
for the accepted language and $\sz(M)$ for the number of states.

\topic{Universal words}
For $h,q\ge1$ the \emph{observers} are all machines in $\DFA(h)$ of size
at most $q$. The \emph{profile} of a word is the set of all observers that
accept it. We say that $y$ \emph{represents} $x$, and write
$x\equiv_{h,q}y$, if $x$ and $y$ have the same
profile. A nonempty word $w$ is \emph{$(h,q)$-universal} if every word
$x$ of length $|w|$ is represented by some factor $y$ of~$w$, that is, by a
block of consecutive letters of~$w$. The \emph{same} $y$ must work for all
observers, but it can be shorter than $x$. For $M\in\DFA(g)$ let $w_h(M)$
be the shortest $(h,\sz(M))$-universal word that $M$ accepts, if there is
one. We break ties lexicographically. We call $M$ the \emph{accepting machine}
and say that it \emph{selects} $w_h(M)$. Its $g$ heads are the
\emph{accepting heads}, and the $h$ heads of an observer are the
\emph{observing heads}.

\topic{An example}
Let $h=q=1$. An observer then sees only the first letter and the set of
letters that occur (Section~\ref{sec:prelim-univ}). So the
factors $\zero,\one,\mathtt{01},\mathtt{10}$ of $\mathtt{010}$ represent all
eight words of length three. If $M\in\DFA(1)$ has one state and accepts
every word, then $w_1(M)=\mathtt{010}$ and $(M,1)\in P_{1,1}$.

\topic{Degrees}
We write $P\lT X$ if the set $P$ is Turing reducible to $X$, and $P\sT X$
if moreover $X\nlT P$. Sets that are Turing reducible to each other have the
same \emph{Turing degree}. Let $\dO$ be the degree of the decidable sets and
$\dH$ the degree of the halting problem. \emph{Intermediate degrees} lie
strictly between $\dO$ and~$\dH$. A c.e.\ set is \emph{c.e.-complete} if
every c.e.\ set is many-one reducible to it.

\subsection{Discussion and further results}\label{sec:discussion}

\ask{Why the longest run?}
We can find $w_h(M)$ by search if it exists. So $P_{g,h}$ is c.e., and
we can compare three questions about this word. Let $g\ge2$. Whether
$w_h(M)$ \emph{exists} is as hard as the halting problem. Whether it
has \emph{length} $n$ is decidable, since we can test all words of
length at most $n$ (Proposition~\ref{prop:three}). For $h\ge2$ the
\emph{longest run} lies strictly between these two.

\ask{Why does a second observing head make the problem easier?}
A second head for $M$ makes the problem undecidable.
A second head for the observers makes them stronger and the problem
easier. The observers restrict the words that $M$ can select. With one
head they are so weak that we can compute a length up to which all profiles
occur. So we can build a machine $M$ that accepts only words containing a
halting computation of a given program, and we know the longest run of
$w_1(M)$ in advance. This encodes the
halting problem. With two heads the observers can check computations, and the
encoding breaks down. If a computation on a short input fits into half the
length of a universal word~$w$, then $w$ must contain a copy of it together
with a run of the same length. So a selected word that contains a long
computation also has a long run.

\ask{Why may the observers be as large as $M$?}
With a constant bound on their size, all profiles would occur up to some
length that does not depend on~$M$. The encoding above would then work for all
$g\ge2$ and $h\ge1$, making the problem as hard as the halting problem.

\ask{What does an extra head change?}
Each extra accepting head gives more automata of a given size. Each
extra observing head lets the observers check more bits.

\begin{theorem}[An extra head]\label{thm:heads}
Fix $g,h\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $h\ge2$, then $P_{g,h}\sT P_{g+1,h}$.
\item If $g\ge2$, then $P_{g,h}\nlT P_{g,h+1}$.
\end{enumerate}
\end{theorem}

By~(a) the problems $P_{2,h},P_{3,h},\ldots$ have strictly increasing
intermediate degrees for each $h\ge2$. One half of~(a) is trivial, since
an extra accepting head can stay idle. By~(b) we cannot recover the
problem for $h$ from the problem for $h+1$. We do not know whether
$P_{g,h+1}\lT P_{g,h}$ holds for $g,h\ge2$. The proof yields a necessary
numerical condition for reducibility. Put $\rho_k:=3\cdot2^k-2k-3$. For $g,h,g',h'\ge2$ we
show in Section~\ref{sec:extra} that $P_{g',h'}\lT P_{g,h}$ implies
$\rho_{g'}/\rho_{h'}\le\rho_g/\rho_h$.

\ask{What if the factors of $w$ must represent words of every length?}
Universality concerns only words of length $|w|$. If we ask the factors
of $w$ to represent \emph{all} words, we get another selected word and
another problem $P^\infty_{g,h}$ (Section~\ref{sec:prelim-univ}).
Table~\ref{tab:overview} compares it with $P_{g,h}$.

\begin{theorem}[Every length]\label{thm:length}
The problem $P^\infty_{g,h}$ is decidable if $g=h=1$. Otherwise it has
the Turing degree of the halting problem.
\end{theorem}

\begin{table}[!hbt]
\centering
\begin{tabular}{@{}lllcll@{}}
\toprule
 &\multicolumn{2}{c}{words of length $|w|$ ($P_{g,h}$)}&&
  \multicolumn{2}{c}{words of every length ($P^\infty_{g,h}$)}\\
\cmidrule{2-3}\cmidrule{5-6}
 & $h=1$ & $h\ge2$ && $h=1$ & $h\ge2$\\
\midrule
$g=1$ & decidable & decidable && decidable & halting problem\\
$g\ge2$ & halting problem & \textbf{intermediate} && halting problem
 & halting problem\\
\bottomrule
\end{tabular}
\caption{The degrees in Theorems~\ref{thm:main} and~\ref{thm:length},
depending on which words the factors of $w$ have to represent.
By Theorem~\ref{thm:heads} the intermediate degrees change with
$g$ and~$h$.}\label{tab:overview}
\end{table}

\subsection{Proof ideas}\label{sec:ideas}

\topic{Accepting machines}
Let $E$ be a c.e.\ set of integers $n\ge5$. We build one machine
$M_E\in\DFA(2)$ that accepts exactly the words
\[
  z_n=\langle n\rangle\,H_n\,\zero^n\one\,u_n\qquad(n\in E).
\]
Here $\langle n\rangle$ encodes $n$, the history $H_n$ certifies that $n$ enters $E$,
and $u_n$ lists all words of lengths $1,\ldots,n-2$ with separators. Two
heads check a history by reading successive configurations in parallel.
The coding makes $\lambda(z_n)=n$. Once $M_E$ is fixed, so is its size
$q$, and the observers of size at most $q$ give rise to only finitely many
profiles. For all large $n$ every profile occurs among the factors
of~$u_n$. So $w_h(M_E)$ exists if $E$ is infinite, and its longest run then
belongs to~$E$.

Undecidability follows by self-reference. Suppose that a procedure
decides $P_{g,h}$. By the recursion theorem we may let $E$ be the set of
$n\ge5$ for which the procedure answers \emph{no} on $(M_E,n)$. At most
one $n$ gets the answer \emph{yes}, so $E$ is infinite. The longest run
$n$ of $w_h(M_E)$ belongs to $E$, so the procedure answers \emph{no}
although $(M_E,n)\in P_{g,h}$.

\topic{What universality forces}
Let $h\ge2$ and let $w$ be $(h,q)$-universal. Take a record $x$ of a
computation, that is, a coded word that consists of its input and its
history, and suppose that $2|x|\le|w|$. Pad $\zero^{|x|}x$ to length $|w|$, and let
a factor $y$ of $w$ represent the result.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
  \node[anchor=east] at (-0.3,1.25) {Word of length $|w|$};
  \draw[thick,fill=mist] (0,1.0) rectangle (2.2,1.5);
  \node at (1.1,1.25) {$\mathtt{0}^{|x|}$};
  \draw[thick,fill=lightbrick] (2.2,1.0) rectangle (4.4,1.5);
  \node at (3.3,1.25) {$x$};
  \draw[thick,fill=gray!10] (4.4,1.0) rectangle (8.6,1.5);
  \node at (6.5,1.25) {arbitrary padding};

  \node[anchor=east] at (-0.3,0.15) {Universal word $w$};
  \draw[thick,fill=gray!6] (0,-0.1) rectangle (8.6,0.4);
  \draw[thick,fill=mist] (2.1,-0.1) rectangle (3.3,0.4);
  \node at (2.7,0.15) {$\mathtt{0}^{|x'|}$};
  \draw[thick,fill=lightbrick] (3.3,-0.1) rectangle (4.5,0.4);
  \node at (3.9,0.15) {$x'$};
  \draw[thick,dashed] (4.5,-0.1) -- (4.5,0.4);
  \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (2.1,-0.18) -- (6.2,-0.18)
    node[midway,below=4pt] {representing factor $y$ of $w$};
\end{tikzpicture}
\end{center}

\noindent
One observer checks that the zero block is as long as the record after
it. Another observer checks the record. For some $c>0$ and all large
$q$, further observers each read one of the first $\lfloor cq^2\rfloor$ input
bits. So $y$ starts with $\zero^{|x'|}x'$ for a
valid record $x'$ with the same input bits. The zero block gives
$|x'|\le\lambda(w)$. In short, whatever a record of length up to $|w|/2$
certifies about these bits is already certified by one of length at
most $\lambda(w)$. So records whose length lies between $\lambda(w)$ and
$|w|/2$ certify nothing new about these bits. We call this interval
\emph{silent}.

If the factors of $w$ must represent words of every length, the bound
$2|x|\le|w|$ disappears. Then $w$ contains a copy of \emph{every} halting
computation that its observers can check. This explains
Theorem~\ref{thm:length}.

\topic{A stopping rule}
Let $\Omega$ be the halting probability of a universal prefix-free
machine and let $Z$ consist of its bits in positions $2,4,6,\ldots$. The
sequence $Z$ is Martin-L\"of random and cannot compute the halting problem. For $h\ge2$ we
decide $P_{g,h}$ with oracle $Z$. Let $\omega_t$ be the best lower bound
on $\Omega$ that a record of length at most $t$ certifies. On input
$(M,n)$ wait for a $t\ge n$ such that $\omega_t$ agrees with $\Omega$ in
the even positions through $n^2$. Search for $w_h(M)$ among the words of
length at most $2t$. If the search fails, answer \emph{no}.

The bits of $\omega_t$ may still change later. Why should this
\emph{temporary} agreement suffice? Suppose that $w=w_h(M)$ has longest
run $n$ but length more than $2t$. Put $q=\sz(M)$. We have
$\lambda(w)=n\le t<|w|/2$, so $t$ lies in the silent interval.
Therefore $\omega_t$ and $\omega_{\lfloor|w|/2\rfloor}$ have the same
first $\lfloor cq^2\rfloor$ bits, and the even ones among them are
correct. Now $M$ alone determines $w$ and hence
$\omega_{\lfloor|w|/2\rfloor}$. So $M$ describes $\Theta(q^2)$ bits of
$Z$, whereas $O(q\log q)$ bits suffice to write $M$ down for fixed~$g$. Randomness
allows this for only finitely many $M$. A finite table corrects these
errors.

\topic{Extra heads}
A sharp version of this comparison proves Theorem~\ref{thm:heads}. For
one computation, a $g$-head machine with $q$ states carries about
$\rho_gq\log q$ relevant bits. The $h$-head observers with $q$ states can
check about $2^{\rho_hq\log q}$ input bits. So the stopping rule works
with the bits of $\Omega$ at any computable set of positions that contains
clearly more than
$(\rho_g/\rho_h)\log m$ of the first $m$ positions. With clearly fewer positions no
reduction works (Theorem~\ref{thm:bits}). To defeat a given reduction, we
watch the oracles for which it answers \emph{no} on an instance $(M,n)$
under our control. As long as these oracles have small
measure, we push $\Omega$ past them by letting more programs halt. Once
they have large measure, we make $(M,n)$ a \emph{yes}-instance and refute
all of them at once.

\subsection{Related work}\label{sec:related}

\topic{Below the halting problem}
The standard proof of Rice's theorem~\cite{Rice} encodes the halting problem in
every nontrivial property of the language of a Turing machine. So no such
property has intermediate degree. Friedberg~\cite{Friedberg} and
Muchnik~\cite{Muchnik} invented the priority method to construct c.e.\ sets
that are undecidable but easier than the halting problem. Yet c.e.\ sets that
were not constructed for this purpose always seem to be decidable or as hard
as the halting problem~\cite{NSS,Simpson}. Martin's conjecture has been
proposed as a partial explanation, see~\cite{Montalban}. The same phenomenon
occurs in complexity theory. If $\mathrm P\ne\mathrm{NP}$, then some problems in
$\mathrm{NP}$ are neither in $\mathrm P$ nor $\mathrm{NP}$-complete, but
Ladner's proof~\cite{Ladner} also constructs them for this purpose. In the
Blum--Shub--Smale model of computation over the real numbers an explicit
example is known: the set of rational numbers is undecidable, but the halting
problem of this model does not reduce to it~\cite{MZ}.

\topic{Problems of prescribed degree}
Several classical kinds of decision problems realize every c.e.\ degree, and
hence also intermediate ones. Examples are the set of theorems of an
axiomatizable theory~\cite{Feferman}, the word problem of a finitely presented
group~\cite{Clapham,Boone}, the ambiguity problem for a decidable class of
context-free grammars~\cite{CS}, and the reachability problem of a
one-dimensional cellular automaton~\cite{Sutner,SutnerCSP}. In each case one
starts from a c.e.\ set of the desired degree and encodes it in a theory, a
group, a class of grammars or an automaton. Sutner~\cite{SutnerCSP} calls all
existence proofs of intermediate degrees artificial, since the constructed sets
are ad hoc. Our problems contain no such encoding. Each of them is specified by two head counts and asks about all
$g$-head automata. Particular c.e.\ sets and the number $\Omega$ enter only in
the proofs.

\topic{Automata and undecidability}
Rosenberg~\cite{Rosenberg} studied multi-head automata, and Yao and
Rivest~\cite{YR} proved that $k+1$ one-way heads accept more languages than
$k$. Holzer, Kutrib and Malcher~\cite{HKM} survey the subject. With two heads
the usual decision problems become undecidable, because two heads can check
the computation of a Turing machine. The idea of encoding computations as words goes
back to Hartmanis~\cite{HartmanisCFL}, who applied it to context-free
languages. Lemma~\ref{lem:check} is a version of it for two-head automata. No computable
function bounds the growth in size when one replaces a $(k+1)$-head automaton
by an equivalent $k$-head automaton~\cite{Kutrib}. Hartmanis and
Hopcroft~\cite{HH} classified well-known undecidable problems about automata
by their degrees, and Hartmanis~\cite{HartmanisACM} studied how decidable
problems become undecidable when the automata get stronger. Endrullis, Shallit
and Smith~\cite{ESS} found natural undecidable problems about ordinary finite
automata. We do not know of an earlier decision problem about finite automata
that has intermediate degree, apart from problems that encode a given c.e.\
set as above.

Theorem~\ref{thm:heads} is based on a count of machines. Domaratzki, Kisman
and Shallit~\cite{DKS} show that one-head automata with $q$ states over an
alphabet with $2^{k'}\ge2$ letters accept $q^{(2^{k'}-1)q}\,2^{\Theta(q)}$ different
languages. While $k'$ heads of our machines move through the input, they read
one of $2^{k'}$ tuples of letters. Our coefficient $\rho_k$ is the largest possible sum of the
numbers $2^{k'}-1$ over the phases of a $k$-head computation
(Section~\ref{sec:coeff}).

\topic{Separating words}
For one observing head the relation $\equiv_{1,q}$ belongs to the
\emph{separating words problem}~\cite{GK,DESW}: how many states suffice to
distinguish two given words $x$ and~$y$? If $|x|=|y|$, then
$\widetilde O(|x|^{1/3})$ states suffice~\cite{Chase}. Recent preprints report
the upper bound $\widetilde O(|x|^{1/4})$~\cite{Bathie} and a
superpolylogarithmic lower bound~\cite{XR}. We fix the number of states instead
and ask which profiles can occur among the factors of a single word. The least number of states that separate two words also
defines the \emph{profinite metric} on words, a basic tool in the theory of
regular languages~\cite{Pin}. Up to details of the machine model, a word $w$
is $(1,q)$-universal if and only if in this metric every word of length $|w|$ has distance
less than $2^{-q}$ from some factor of~$w$. Shallit and Wang~\cite{SW} measure
the complexity of a word by the smallest automaton that accepts it and no
other word of the same length. Our machines $M$ also single out one word. For
$g\ge2$ its length is not bounded by any computable function of $M$, by
Proposition~\ref{prop:three}.

\topic{Universal words and shortest words}
In combinatorics a word is called universal if it contains every word of a
given length as a factor, like a linearized de Bruijn cycle~\cite{CDG,CKMS}.
Barker et al.~\cite{Barker} study words that contain every word of a given
length as a subsequence. Adamson et al.~\cite{Adamson} and Fazekas et
al.~\cite{Fazekas} ask whether the language of a given automaton or grammar
contains such a word. In both cases the word contains literal copies. We only
require factors that look the same to the observers. Rampersad, Shallit and
Xu~\cite{RSX} decide in polynomial time whether every word is a factor of some
word in the language of a given DFA. By Proposition~\ref{prop:oneacc} this
condition also characterizes the existence of $w_h(M)$ for a one-head
machine~$M$, whatever the number $h$ of observing heads. Finally, $w_h(M)$ is
a shortest accepted word with a given property. The length of such words has
been studied for properties like being a palindrome or a
power~\cite{Anderson} and for languages that are specified in other
ways~\cite{AASS}.

\topic{\boldmath$\K$-trivial sets}
Daley~\cite{Daley} and Ku\v{c}era~\cite{Kucera} solved Post's problem without
priorities, the former by his busy beaver method and the latter by randomness.
Downey, Hirschfeldt, Nies and Stephan~\cite{DHNS} gave a particularly simple
solution by a set that is \emph{$\K$-trivial}. This means that its initial
segments have the least possible prefix-free complexity, up to a constant.
Hirschfeldt, Nies and Stephan~\cite{HNS} proved that every c.e.\ set that is
computable from an incomplete random sequence, that is, from one that does not
compute the halting problem, is $\K$-trivial. By
Proposition~\ref{prop:stop} this applies to $P_{g,h}$ whenever $h\ge2$. So
these problems inherit the properties of $\K$-trivial sets. For example, they
are \emph{low}~\cite{NiesLow}: the halting problem for programs with oracle
$P_{g,h}$ is no harder than the ordinary halting problem. Conversely, every
$\K$-trivial set is computable from some incomplete random
sequence~\cite{BDG}. So an upper bound like the one in
Proposition~\ref{prop:stop} exists exactly for the c.e.\ problems that are
$\K$-trivial.

\topic{\boldmath Parts of $\Omega$}
Barmpalias, Fang and Lewis-Pye~\cite{BFL} determine how many of the first bits
of $\Omega$ suffice to decide c.e.\ sets. Theorem~\ref{thm:bits} asks instead
which bits one can omit. For an infinite computable set $I$ of positions let
$\Oi$ be the sequence of the bits of $\Omega$ at these positions. Greenberg,
Miller, Nies and Turetsky~\cite{GMNT} show that the numbers
$|I\cap\{1,\ldots,m\}|$, up to a constant, determine which $\K$-trivial sets
are computable from~$\Oi$. For $P_{g,h}$ with $g,h\ge2$,
Theorem~\ref{thm:bits} shows that the threshold for these numbers lies at
$(\rho_g/\rho_h)\log m$. Two consequences locate our problems among the
$\K$-trivial sets. First, the bits in any infinite arithmetic progression of
positions suffice to compute $P_{g,h}$. So $P_{g,h}$ lies in all classes of
the dense hierarchy of Greenberg, Miller and Nies~\cite{GMN}. Each of these
classes belongs to a rational number $i/j<1$ and contains the sets that can be
computed from every choice of $i$ among $j$ interleaved parts of some random
sequence.
Second, if $I$ is sparse enough, then $\Oi$ does not compute $P_{g,h}$. So
$P_{g,h}$ is not \emph{strongly jump-traceable}. This property is a strong form of
lowness, and all sets that have it are computable from $\Oi$ for every~$I$~\cite{GMNT}.

\subsection{Organization}\label{sec:organization}

Section~\ref{sec:prelim} contains the formal definitions.
Figure~\ref{fig:structure} shows how the proofs of the main theorems depend on
each other. The proofs have two sides. On the \emph{accepting side} we build
machines $M$ for which we control the word $w_h(M)$. On the \emph{observing
side} we show what every universal word must contain. Both sides start from
Lemma~\ref{lem:check}, by which two heads can check a computation.
Section~\ref{sec:records} treats them one after the other.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\footnotesize,
  box/.style={draw=ink,fill=white,rounded corners=2pt,align=center,
    text width=4cm,minimum height=1.08cm,inner sep=3pt},
  acc/.style={box,draw=brick,fill=lightbrick},
  obs/.style={box,draw=sea,fill=mist},
  thm/.style={box,very thick},
  sec/.style={anchor=north west,text=black!65,inner sep=3pt}]
  \foreach \t/\b in {1.05/-.7,-.9/-3.1,-3.3/-6.5,-6.7/-7.95}
    \fill[black!5] (-2.55,\t) rectangle (13.15,\b);
  \node[sec] at (-2.2,1.05) {Section~\ref{sec:records}};
  \node[sec] at (-2.2,-.9) {Section~\ref{sec:class}};
  \node[sec] at (-2.2,-3.3) {Section~\ref{sec:extra}};
  \node[sec] at (-2.2,-6.7) {Section~\ref{sec:alllen}};
  \node[brick] at (0,1.35) {\textbf{Accepting side}};
  \node[sea] at (10.6,1.35) {\textbf{Observing side}};
  \node[acc] (accept) at (0,0) {\textbf{Lemma~\ref{lem:accept}}\\ a machine for each c.e.\ set};
  \node[box] (check) at (5.3,0) {\textbf{Lemma~\ref{lem:check}}\\ checking a computation};
  \node[obs] (copy) at (10.6,0) {\textbf{Lemma~\ref{lem:copy}}\\ short copies of records};
  \node[acc] (undec) at (0,-2) {\textbf{Proposition~\ref{prop:undec}}\\ $P_{g,h}$ is undecidable};
  \node[thm] (class) at (5.3,-2) {\textbf{Theorem~\ref{thm:main}}\\
    (i) Proposition~\ref{prop:oneacc}\\ (ii) Lemmas~\ref{lem:accept} and~\ref{lem:oneobs}\\
    (iii) Propositions~\ref{prop:undec} and~\ref{prop:stop}};
  \node[obs] (stop) at (10.6,-2) {\textbf{Lemma~\ref{lem:stable}, Proposition~\ref{prop:stop}}\\ silence, so $P_{g,h}\lT Z$};
  \node[acc] (control) at (0,-4.35) {\textbf{Lemma~\ref{lem:control}} (App.~\ref{app:control})\\ many machines of one size};
  \node[box] (count) at (5.3,-4.35) {\textbf{Lemma~\ref{lem:sublang}}\\ upper bounds for both sides};
  \node[obs] (exact) at (10.6,-4.35) {\textbf{Lemmas~\ref{lem:bits}} (App.~\ref{app:list}), \textbf{\ref{lem:listcopy}}\\ exact copies of records};
  \node[thm] (few) at (0,-5.85) {\textbf{Theorem~\ref{thm:bits}(b)}\\ too few bits of $\Omega$};
  \node[thm] (heads) at (5.3,-5.85) {\textbf{Theorem~\ref{thm:heads}}\\ an extra head};
  \node[thm] (enough) at (10.6,-5.85) {\textbf{Theorem~\ref{thm:bits}(a)}\\ enough bits of $\Omega$};
  \node[thm,text width=11.4cm] (len) at (5.3,-7.33) {\textbf{Theorem~\ref{thm:length}}\\
    Proposition~\ref{prop:oneacc}, Lemmas~\ref{lem:accept} and~\ref{lem:oneobs}, and two tests from the proof of Lemma~\ref{lem:copy}};
  \draw[->] (check) -- (accept);
  \draw[->] (check) -- (copy);
  \draw[->] (accept) -- (undec);
  \draw[->] (copy) -- (stop);
  \draw[->] (undec) -- (class);
  \draw[->] (stop) -- (class);
  \draw[->] (control) -- (few);
  \draw[->] (exact) -- (enough);
  \draw[->] (count) -- (few);
  \draw[->] (count) -- (enough);
  \draw[->] (few) -- (heads);
  \draw[->] (enough) -- (heads);
  \draw[->,dashed] (accept.west) -- ++(-.2,0) |- (control.west);
  \draw[->,dashed] (copy.east) -- ++(.2,0) |- (exact.east);
\end{tikzpicture}
\caption{The structure of the proofs. A dashed arrow leads to a sharper version
of a construction. For $g=1$ or $h=1$, Theorem~\ref{thm:heads} follows from
Theorem~\ref{thm:main}.}\label{fig:structure}
\end{figure}

\topic{Section~\ref{sec:class}: Theorem~\ref{thm:main}}
The set $P_{g,h}$ is c.e.\ by
Proposition~\ref{prop:three}. The three cases have separate proofs.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For one accepting head, Proposition~\ref{prop:oneacc} decides whether
$w_h(M)$ exists. If it does, we find it by search. This case needs no
computation histories.
\item For one observing head, Lemma~\ref{lem:oneobs} computes a length up to which
all profiles occur. So the machines of
Lemma~\ref{lem:accept} can encode the halting problem.
\item The intermediate case has two independent halves, one from each side.
Undecidability (Proposition~\ref{prop:undec}) follows from
Lemma~\ref{lem:accept} by self-reference. The only fact about the observers that
we use is that there are finitely many of them. Incompleteness (Proposition~\ref{prop:stop})
follows from Lemma~\ref{lem:copy} by way of the silence property in
Lemma~\ref{lem:stable} and the stopping rule. The only fact about the machine $M$
that we use is that it has a short description.
\end{enumerate}

\topic{Section~\ref{sec:extra}: Theorem~\ref{thm:heads}}
We derive this theorem from
Theorem~\ref{thm:main}, which covers the cases with $g=1$ or $h=1$, and from
Theorem~\ref{thm:bits}, which determines how many bits of $\Omega$ we need to
compute $P_{g,h}$ for $g,h\ge2$. Theorem~\ref{thm:bits} sharpens both halves of
the intermediate case. For part~(a) we improve the observing side.
Lemma~\ref{lem:bits} lets the observers check exponentially many input bits,
and so the short copies of Lemma~\ref{lem:copy} become exact copies in
Lemma~\ref{lem:listcopy}. For part~(b) we improve the accepting side. Lemma~\ref{lem:control} replaces the
single machine of Lemma~\ref{lem:accept} by exponentially many machines of the
same size, all controlled by a single enumeration. By Lemma~\ref{lem:sublang} both
improvements are optimal up to lower-order terms, and the proof of each part
uses the bound for the other side. The two
constructions are technical, and we carry them out in
Appendices~\ref{app:list} and~\ref{app:control}. The second one reuses parts of the
first.

\topic{Section~\ref{sec:alllen}: Theorem~\ref{thm:length}}
The proof reuses parts of the proof of Theorem~\ref{thm:main}.
For one observing head these are Proposition~\ref{prop:oneacc},
Lemma~\ref{lem:oneobs} and the encoding of the halting problem. For
$h\ge2$ we need two of the tests from the proof of Lemma~\ref{lem:copy}. Nothing
here depends on Section~\ref{sec:extra}.

\medskip\noindent
A reader who is mainly interested in the intermediate degree can read
Sections~\ref{sec:prelim}, \ref{sec:records} and~\ref{sec:class} and skip the
rest.

\section{Preliminaries}\label{sec:prelim}

\subsection{Words and automata}\label{sec:prelim-automata}

\topic{Words}
Let $\Sigma=\bits$. Write $\Sigma^*$ for the set of finite words,
$\Sigma^b$ for the words of length $b$, and $\Sigma^+$ for the nonempty
words. The empty word is~$\varepsilon$, and $a^r$ consists of $r$ copies of
the letter $a$. A \emph{factor} of $w$ is a word $y$ with $w=uyv$ for some
$u,v\in\Sigma^*$, and $\Fact(w)$ is the set of all factors of~$w$. A
\emph{run} is a factor of the form~$a^r$, and $\lambda(w)$ is the length of
the longest run of~$w$. We also call $\lambda(w)$ itself the longest run.
All logarithms are binary, and the constant in $O_k(\cdot)$ may depend
on~$k$.

\topic{Automata}
Fix $k\ge1$ and distinct endmarkers
$\triangleright,\triangleleft\notin\Sigma$. A
\emph{deterministic one-way $k$-head automaton} $M\in\DFA(k)$ has
\emph{states} $1,\ldots,q$, the initial state~$1$ and a total transition
function
\[
  \delta\colon\{1,\ldots,q\}\times
  (\Sigma\cup\{\triangleright,\triangleleft\})^k\longrightarrow
  \bigl(\{1,\ldots,q\}\times\{0,1\}^k\bigr)\cup\{\acc,\rej\}.
\]
Its \emph{size} is $\sz(M)=q$. We count all states, including unreachable
ones. The two halting actions $\acc$ and $\rej$ are not states.

On input $u\in\Sigma^*$ the tape holds $\triangleright u\triangleleft$ in
its cells $0,\ldots,|u|+1$. All heads start on cell~$0$. Suppose that $M$ is
in state $s$ with its heads on the cells $i_1,\ldots,i_k$, and let $\sigma$
be the tuple of the $k$ symbols on these cells. If $\delta(s,\sigma)$ is
$\acc$ or $\rej$, then $M$ halts and accepts or rejects. If
$\delta(s,\sigma)=(s',(d_1,\ldots,d_k))$, then $M$ enters $s'$ and moves
head $j$ to cell $\min(|u|+1,i_j+d_j)$ for each~$j$. In particular, a head on
$\triangleleft$ stays there. The machine cannot sense whether two heads are
on the same cell. If $M$ never halts on $u$, it rejects $u$.

There are $q(|u|+2)^k$ configurations on input $u$, so
acceptance is decidable by detecting loops. For fixed $k$ the transition
function has $q4^k$ entries with $2^kq+2$ possible values each. Hence there
are finitely many machines of each size, and a machine of size $q$ has a
self-delimiting binary code of length $O_k(q\log(q+1))$.

A machine in $\DFA(k)$ is also a machine in $\DFA(k+1)$ with the same size
and language, since the extra head can stay on~$\triangleright$. In
particular every one-head test with at most $q$ states is an observer of
size at most~$q$ for every~$h$.

\begin{remark}[Unused states]
We sometimes pad a machine with unused states to reach a prescribed size.
This convention is harmless. Until the first head moves, a computation
does not depend on the input. Hence we may change the transitions on
$(\triangleright,\ldots,\triangleright)$ so that the machine first
visits all its states and then makes its first move, or halts, as before.
This changes neither the language nor the size.
\end{remark}

\subsection{Profiles and universal words}\label{sec:prelim-univ}

Fix $h,q\ge1$ and recall that the observers are all machines in
$\DFA(h)$ of size at most~$q$. We write $\prof_{h,q}(u)$ for the profile of a word
$u$, that is, for the set of all observers that accept~$u$, and we say that $u$
\emph{realizes} this profile. Recall also that $y$ represents $x$, written
$x\equiv_{h,q}y$, if $x$ and $y$ have the same profile. The empty
word has a profile of its own, since one state can test emptiness. Let $F_h(q)$ be the number
of profiles of nonempty words.

A word $w\in\Sigma^+$ \emph{covers length $b$ at size $q$} if for every
$x\in\Sigma^b$ there is a $y\in\Fact(w)$ with $x\equiv_{h,q}y$. We leave $h$
implicit. Thus $w$ is $(h,q)$-universal if and only if it covers its own
length at size $q$. It covers every length at size $q$ if and only if its factors
realize all $F_h(q)$ profiles of nonempty words. We obtain such
a word by concatenating one representative of each profile.

Let $M\in\DFA(g)$ and $q=\sz(M)$. Then $w_h(M)$ is the least $(h,q)$-universal
word in $L(M)$ in \emph{shortlex order}, that is, by length and then
lexicographically with $\zero<\one$. Let $w_h^\infty(M)$ be the shortlex-least
word in $L(M)$ that covers every length at size~$q$, if there is one, and put
\[
  P_{g,h}^\infty:=\{(M,n):M\in\DFA(g),\ w_h^\infty(M)\text{ exists, and }
  \lambda(w_h^\infty(M))=n\}.
\]

\topic{Why $\mathtt{010}$ works}
Let $h=q=1$ and consider an observer that reaches the input. In its only
state it moves on both letters, on neither, or on one of them. On a letter
where it does not move, it halts or loops. Accordingly, its answer depends
on nothing, on the first letter, or on the presence of the
other letter, respectively. The table lists the resulting four classes of nonempty words
with the same profile and underlines a representative of each in $\mathtt{010}$.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Words of length three & Class in $\Sigma^+$ & Factor of $\mathtt{010}$\\
\midrule
$\mathtt{000}$ & $\zero^+$ & $\underline{\zero}\mathtt{10}$ \\
$\mathtt{111}$ & $\one^+$ & $\zero\underline{\one}\zero$ \\
$\mathtt{001},\mathtt{010},\mathtt{011}$ & $\zero^+\one\Sigma^*$ & $\underline{\mathtt{01}}\zero$ \\
$\mathtt{100},\mathtt{101},\mathtt{110}$ & $\one^+\zero\Sigma^*$ & $\zero\underline{\mathtt{10}}$ \\
\bottomrule
\end{tabular}
\end{center}

\noindent
No shorter word is universal. A word of length one misses the other letter.
At length two all four classes occur, but a word of length two has at most
three nonempty factors.

\begin{lemma}[Basic bounds]\label{lem:basic}
Let $h,q\ge1$ and let $w$ be $(h,q)$-universal. Then every word of length
$q$ is a factor of $w$. In particular $q\le\lambda(w)<|w|$ and
$|w|\ge2^q$.
\end{lemma}

\begin{proof}
Put $r=\min(q,|w|)$ and let $v\in\Sigma^r$. A one-head observer with $r$
states can check that its input starts with $v$. A factor of $w$ that
represents an extension of $v$ to length $|w|$ therefore starts with $v$.
So $w$ has $2^r$ different factors of length $r$, which gives
$|w|\ge2^r+r-1>r$ and hence $r=q$. The factors $\zero^q$ and $\one^q$ give
the bounds on $\lambda(w)$.
\end{proof}

\subsection{Computability and randomness}\label{sec:prelim-comp}

We follow Nies~\cite{Nies} and use effective binary codes for finite
objects such as machines, programs and pairs $(M,n)$. Let
$\Phi_0,\Phi_1,\ldots$ list the Turing functionals, and write
$\Phi_e^X(v)$ for the output of $\Phi_e$ with oracle $X$ on input $v$, if
it is defined. Thus $P\lT X$ means that some $\Phi_e^X$ decides $P$. The
halting problem is c.e.-complete. An oracle is \emph{incomplete} if it does
not compute the halting problem.

We use the recursion theorem in the following form. When we describe an
enumeration of a c.e.\ set $E$, we may assume that we know an index of $E$.
So the enumeration may use objects that we compute from this index, for
example a machine that depends on~$E$.

\topic{Randomness}
Fix a universal prefix-free machine $\Uni$. No halting input is a proper
prefix of another one, and for every prefix-free machine $\Vni$ there is a
word $\zeta$ such that $\Uni(\zeta\pi)=\Vni(\pi)$ for all $\pi$. We can
compute $\zeta$ from an index of $\Vni$. Let $\K(u)$, the \emph{prefix-free
complexity} of~$u$, be the length of a
shortest $\pi$ with $\Uni(\pi)=u$. We identify the bits $0$ and $1$ with the
letters $\zero$ and $\one$. For a sequence $X$ of bits let the word $\cut Xj$
consist of its first $j$ bits. We number positions from one. We call $X$ \emph{random} if $\K(\cut Xj)\ge j-O(1)$
for all $j$. By the Levin--Schnorr theorem this is Martin-L\"of
randomness~\cite[Theorem~3.2.9]{Nies}.

The halting probability of $\Uni$ is
$\Omega:=\sum_{\pi\in\dom(\Uni)}2^{-|\pi|}$. It is the limit of an
increasing computable sequence of dyadic rationals. We identify $\Omega$
with its binary expansion. This sequence is random and has degree~$\dH$. In
particular $\Omega$ is not a dyadic rational.

For an infinite computable set $I$ of positive integers let $\Oi$ list the
bits of $\Omega$ at the positions in $I$ in increasing order. This sequence
is random. Indeed, let $m$ be the $j$th element of $I$, and append the
missing $m-j$ bits literally to a shortest program for $\cut{\Oi}j$. Since $j$
determines $m$, we need not encode the length of the appended part. So
$\K(\cut\Omega m)\le\K(\cut{\Oi}j)+(m-j)+O(1)$, and hence
$\K(\cut{\Oi}j)\ge j-O(1)$. If the complement of $I$ is
infinite as well, then its bits are random relative to $\Oi$ by van
Lambalgen's theorem~\cite{vL,Nies}. Hence $\Oi$ does not compute $\Omega$,
and $\Oi$ is incomplete. In particular this holds for
\[
  Z:=\Omega_{\{2,4,6,\ldots\}} .
\]

\section{Checking computations with two heads}\label{sec:records}

\subsection{Histories}\label{sec:verify}

\topic{Coding}
For each construction fix a finite alphabet that contains all tape symbols,
marks, separators and terminators in it. Assign distinct binary codewords of
one common length to the symbols, each of the form $\one v\one$ with
$v\in\{\mathtt{01},\mathtt{10}\}^+$. Every nonempty coded text begins and
ends with $\one$ and has no run longer than four.

\topic{Computations}
We use deterministic Turing machines with one tape that is infinite to the
right. A machine $R$ \emph{computes} $V\in\Sigma^*$ from $U\in\Sigma^+$ if,
started on $U$ at the left end of an otherwise blank tape, it makes at least
one step and halts with $V$ at the left end of an otherwise blank tape. The
\emph{history} $H$ of this computation is the coded list of its successive
configurations. We write each configuration as a row with one symbol per
tape cell and mark the position and the state of the head. Row boundaries
separate the rows, and the last row is marked as halting. All rows have the
same width, namely the smallest one that contains all cells that are visited
or nonblank at some time. Hence $R$ and $U$ determine $H$.

\begin{lemma}[Computation check]\label{lem:check}
Fix a Turing machine $R$ and a one-way finite automaton that recognizes the end
of $U$ when it reads the input from the beginning of~$U$. A deterministic two-head
automaton can verify that a block has the form $UHV$, where $U\in\Sigma^+$, $H$
is the history of $R$ on $U$, and $V$
is the output of this computation. It starts with Head~$1$ at the
beginning of $U$ and Head~$2$ at the beginning of $H$. After success
Head~$1$ is at the beginning of $V$ and Head~$2$ is immediately after $V$.
The number of states depends only on $R$ and on the automaton that recognizes the
end of~$U$.
\end{lemma}

\begin{proof}
First compare $U$ with the first row of $H$. Head~$1$ advances by one bit
while Head~$2$ decodes one cell. Check the initial state and the position of
the marked cell. At the end of $U$, Head~$1$ is at the beginning of $H$ and
hence of the first row. It waits there while Head~$2$ checks that the rest of
the first row is blank. Now the heads are at the beginnings of the first two
rows.

Compare consecutive rows cell by cell. Away from the marked cell and its
neighbors, corresponding cells must agree. Near the marked cell a buffer of
constant size suffices to check the transition of $R$. Check also that
consecutive rows have equal width, that each row has one marked cell, that
exactly the last row is halting, and that the last column is visited or
nonblank in some row.

After the last comparison Head~$1$ is at the beginning of the last row and
Head~$2$ is at the beginning of $V$. Compare the nonblank cells of this row
with $V$ bit by bit and check that the remaining cells are blank. This
determines $|V|$, also for $V=\varepsilon$, and leaves the heads at the
required positions.
\end{proof}

At the start one head can wait at the beginning of $U$ while the other one
moves to the beginning of $H$. To check that $UHV$ is the whole input, we
require $\triangleleft$ under Head~$2$ at the end.

\subsection{Accepting machines}\label{sec:meet}

\begin{lemma}[Accepting machines]\label{lem:accept}
Let $g\ge2$. From an index of a c.e.\ set $E\subseteq\{5,6,\ldots\}$ we can
compute a machine $M_E\in\DFA(g)$ that accepts exactly one word $z_n$ for
each $n\in E$, and no other word. We have $\lambda(z_n)=n$, and $z_n$
contains every nonempty word of length at most $n-2$. If $E$ is infinite, then
$w_h(M_E)$ exists for every $h\ge1$.
\end{lemma}

\begin{proof}
For $n\ge5$ let $u_n$ be the concatenation of all nonempty words of length at
most $n-2$ in shortlex order, each followed by $\mathtt{01}$. A run inside
one of these words grows by at most one letter at its boundary, by the
preceding $\one$ or by the following $\zero$ but not by both. Hence
$\lambda(\one u_n)\le n-1$.

Let $\langle n\rangle$ be the coded binary representation of $n$, followed by
a coded terminator. Let $R$ be a Turing machine that checks that its input has
the form $\langle n\rangle$ with $n\ge5$, enumerates $E$ until $n$ appears, and then outputs
$\zero^n\one u_n$. It diverges if the format is wrong or if $n\notin E$. By
Lemma~\ref{lem:check} there is a machine $M_E\in\DFA(g)$, with $g-2$ idle
heads, that accepts exactly the words
\[
  z_n:=\langle n\rangle\,H_n\,\zero^n\one\,u_n\qquad(n\in E),
\]
where $H_n$ is the history of $R$ on $\langle n\rangle$. The coded text $\langle n\rangle H_n$ ends
with $\one$ and has no run longer than four. Since $n\ge5$ and
$\lambda(\one u_n)<n$, we get $\lambda(z_n)=n$, attained only by the block~$\zero^n$.

Finally let $h\ge1$ and put $q=\sz(M_E)$. If every profile of a nonempty word at size $q$ is
realized by a word of length at most $n-2$, then $z_n$ covers every length at
size~$q$. There are finitely many profiles, so this holds for all large $n$.
Hence $w_h(M_E)$ exists if $E$ is infinite.
\end{proof}

\begin{proposition}[Three questions]\label{prop:three}
Let $g,h\ge1$. The set $P_{g,h}$ is c.e.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The set $\{M\in\DFA(g):w_h(M)\text{ exists}\}$ is c.e., and it is
c.e.-complete if $g\ge2$.
\item The set $\{(M,n):M\in\DFA(g),\ w_h(M)\text{ exists, and }
|w_h(M)|=n\}$ is decidable.
\end{enumerate}
\end{proposition}

\begin{proof}
Given $M$, we test the nonempty words in shortlex order until we find
$w_h(M)$. Each test is effective, because acceptance is decidable and there
are finitely many observers. For~(b) we stop after the words of length~$n$.
For the c.e.-completeness in~(a), let $g\ge2$ and map a program $e$ to $M_E$ with
$E=\{n\ge5:e\text{ halts}\}$. This set is infinite if $e$ halts and empty
otherwise. By Lemma~\ref{lem:accept} the word $w_h(M_E)$ exists if and only if $e$
halts.
\end{proof}

\subsection{Short copies}\label{sec:shortcopy}

We now turn to the observers.

\topic{Pages and records}
A \emph{page} stores bits in coded lines of lengths $1,2,3,\ldots$, each
followed by a separator. A terminator ends the page. The last line may be
short, and missing bits count as zero. A one-head observer reads bit $i$ by
counting line separators and then cells within the line. Both counts are
$O(\sqrt i)$ and they are carried out one after the other, so
$O(\sqrt i)+O(1)$ states suffice. For instance, bit~$8$ is the second bit of
the fourth line.

A \emph{record machine} is a Turing machine $R$ that checks that its input is
a page, performs some computation, and then either diverges or erases its tape
and halts. A \emph{record} of $R$ is a word $x=UH\ee$, where $U$ is a page,
$H$ is the history of $R$ on $U$ with output $\varepsilon$, and $\ee$ is a
reserved coded terminator.

\begin{lemma}[Short copies]\label{lem:copy}
Let $h\ge2$ and let $R$ be a record machine. There is a rational
$c\in(0,1]$ such that the following holds for all large $q$. Let $w$ cover
length $b$ at size $q$ and let $x$ be a record of $R$ with $2|x|\le b$. Then
$w$ has a factor $\zero^{|x'|}x'$, where $x'$ is a record of $R$ whose first
$\lfloor cq^2\rfloor$ page bits agree with those of $x$. In particular
$|x'|\le\lambda(w)$.
\end{lemma}

\begin{proof}
Extend $\zero^{|x|}x$ to a word $v$ of length $b$, and let $y\in\Fact(w)$
represent~$v$. We apply the following tests to this one factor $y$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Is the initial zero block nonempty and as long as the coded text after
it, up to and including the first codeword $\ee$? One head waits at the first zero while another one
moves to the first $\one$. Then both advance together, and the first head must
arrive at this $\one$ when the second one completes $\ee$.
\item Is the coded text after the zero block, up to and including the first codeword
$\ee$, a record of $R$? Two heads decide this by Lemma~\ref{lem:check}.
\item For each $i$ with $1\le i\le\lfloor cq^2\rfloor$, is bit $i$ of the page after the zero
block equal to $\one$? One head decides this with $O(\sqrt c\,q)+O(1)$ states.
\end{enumerate}
The tests~(i) and~(ii) have a fixed number of states. If $c$ is small enough
and $q$ is large, all tests are observers of size at most $q$. The word $v$
passes~(i) and~(ii), so $y$ starts with $\zero^{|x'|}x'$ for a record $x'$ of
$R$. By~(iii) the first $\lfloor cq^2\rfloor$ page bits of $x'$ and $x$ agree.
\end{proof}

\section{The classification}\label{sec:class}

By Proposition~\ref{prop:three} the set $P_{g,h}$ is c.e. We prove the rest of
Theorem~\ref{thm:main} case by case.

\subsection{One accepting head}\label{sec:oneacc}

\begin{proposition}[One accepting head]\label{prop:oneacc}
For $M\in\DFA(1)$ of size $q$ and $h\ge1$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The word $w_h(M)$ exists.
\item Some word in $L(M)$ covers every length at size~$q$.
\item Every word is a factor of some word in $L(M)$.
\end{enumerate}
Condition~\textup{(c)} is decidable.
\end{proposition}

\begin{proof}
Put $L=L(M)$, and let $\Fact(L)=\bigcup_{v\in L}\Fact(v)$ be the set of all factors
of words in~$L$. If~(c) holds, then some word in $L$ contains representatives of all
profiles of nonempty words. This gives~(b),
and~(b) implies~(a).

Now suppose that $\Fact(L)\ne\Sigma^*$. Then $M$ never accepts before its
head reaches $\triangleleft$, since otherwise $L$ would contain all extensions
of some word. For states $s,s'$ and a letter $a$ write $s\step{a}s'$ if $M$, when
it is in state $s$ on a cell with letter $a$, later enters the next cell in
state~$s'$. For given $s$ and $a$ there is at most one such~$s'$. Let $S_0$ be the
set of states in which $M$ enters a new cell in some accepting
computation. We say that $y=y_1\cdots y_m$ \emph{survives} from
$s_0\in S_0$ if there are states $s_1,\ldots,s_m\in S_0$ with
$s_{i-1}\step{y_i}s_i$ for all $i$. Then
\[
  y\in\Fact(L)\iff y\text{ survives from some }s_0\in S_0 .
\]
The direction from left to right holds by definition. Conversely, let $y$ survive
from $s_0$ with the states $s_1,\ldots,s_m$. Choose $u_1v_1\in L$ such that $M$ enters
the first cell after $u_1$ in state $s_0$, and $u_2v_2\in L$ such that $M$ enters the
first cell after $u_2$ in state $s_m$. (If $v_1$ or $v_2$ is empty, the respective cell
contains~$\triangleleft$.) Since $M$ is deterministic and one-way, it
accepts~$u_1yv_2$.

For each $s_0\in S_0$ an observer with $|S_0|\le q$ states can test whether $y$
survives from $s_0$. Hence membership in $\Fact(L)$ depends only on the profile
of~$y$.

Moreover, for $1\le i\le m$ let $S_i$ be the set of all $s'\in S_0$ such that
$s\step{y_i}s'$ for some $s\in S_{i-1}$. Then $S_{i-1}$ and $y_i$ determine $S_i$, and
$y\in\Fact(L)$ if and only if $S_m\ne\emptyset$. While we read a shortest word
outside $\Fact(L)$, no set occurs twice. So this word has length less than $2^q$. We can find out by searching
finite graphs whether $M$ can accept before $\triangleleft$, and we can compute $S_0$
in the same way. Hence~(c) is decidable.

Finally suppose that $w\in L$ is $(h,q)$-universal. We have $|w|\ge2^q$ by
Lemma~\ref{lem:basic}. So we can extend a shortest word outside $\Fact(L)$ to a
word $x\notin\Fact(L)$ of length $|w|$. A factor of $w$ that represents $x$
belongs to $\Fact(L)$ and has the profile of~$x$, a contradiction. Thus~(a)
implies~(c).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)]
On input $(M,n)$ decide whether $w_h(M)$ exists. If it does, find it by search
and compare its longest run with~$n$.
\end{proof}

\subsection{Two or more accepting heads}\label{sec:undec}

\begin{proposition}[Undecidability]\label{prop:undec}
If $g\ge2$ and $h\ge1$, then $P_{g,h}$ is undecidable.
\end{proposition}

\begin{proof}
Suppose that $P_{g,h}$ is decidable. By the recursion theorem there is a c.e.\
set
\[
  E=\{n\ge5:(M_E,n)\notin P_{g,h}\},
\]
where $M_E$ is the machine of Lemma~\ref{lem:accept}. At most one $n$ satisfies
$(M_E,n)\in P_{g,h}$. Hence $E$ is infinite, and $w_h(M_E)$ exists by the same lemma. Let $n$ be its
longest run. By definition $(M_E,n)\in P_{g,h}$, and hence $n\notin E$. But the
longest run of every word in $L(M_E)$ belongs to~$E$.
\end{proof}

\subsection{One observing head}\label{sec:oneobs}

\begin{lemma}[Profiles for one observing head]\label{lem:oneobs}
There is a computable function $f$ such that every profile $\prof_{1,q}(u)$ with
$q\ge1$ and $u\in\Sigma^+$ is realized by a nonempty word of length at most
$f(q)$.
\end{lemma}

\begin{proof}
If $u\equiv_{1,q}v$ and $a\in\Sigma$, then $ua\equiv_{1,q}va$. Indeed, let $A$
be a one-head observer of size at most $q$. For each state $s$ we determine
whether $A$ accepts if it is in state $s$ on the last letter~$a$, and we let
the machine halt with this answer in state $s$ on $\triangleleft$. The
resulting observer has the same size and accepts $u$ if and only if $A$
accepts~$ua$.

Now let $u$ be a shortest nonempty word with a given profile. If two nonempty
prefixes of $u$ had the same profile, we could replace the longer one by the
shorter one and obtain a shorter word with the same profile. Hence $|u|\le F_1(q)$.
Let $f(q)$ be the number of all sets of observers. It is computable from $q$ and
at least $F_1(q)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
Let $g\ge2$. The set $P_{g,1}$ is c.e.\ by Proposition~\ref{prop:three}. Let $e$
be a program. By the recursion theorem we can compute from $e$ an index of a
c.e.\ set $E$ such that
\[
  E=\begin{cases}\{n\}&\text{if $e$ halts,}\\
  \emptyset&\text{otherwise,}\end{cases}
  \qquad\text{where}\qquad n:=\max\{5,\ f(\sz(M_E))+2\}.
\]
The number $n$ is computable from $e$, whether or not $e$ halts. If $e$
halts, then $M_E$ accepts only the word $z_n$. This word contains every
nonempty word of length at most $f(\sz(M_E))$ and therefore covers every
length. So $w_1(M_E)=z_n$ and $(M_E,n)\in P_{g,1}$. If $e$ does
not halt, then $L(M_E)=\emptyset$. Hence $e\mapsto(M_E,n)$ is a
many-one reduction from the halting problem to $P_{g,1}$.
\end{proof}

For $h\ge2$ no computable function bounds the length up to which all profiles occur,
since observers can check the halting computation of a given program. So this argument
does not extend to $h\ge2$.

\subsection{Two or more observing heads}\label{sec:stop}

Let $h\ge2$. We show that $P_{g,h}$ is computable from the incomplete random
sequence $Z$ of Section~\ref{sec:prelim-comp}. To know when to stop a search, we
measure time by the lengths of records.

Let $R_\Omega$ be the record machine that reads its page as the binary expansion
of a dyadic rational $r\in[0,1)$ and enumerates the halting inputs $\pi$ of $\Uni$ until
the sum of their weights $2^{-|\pi|}$ exceeds~$r$. So there is a record for $r$ if
and only if $r<\Omega$. For $t\ge0$ let
\[
  \omega_t:=\max\bigl(\{0\}\cup\{r:R_\Omega\text{ has a record for $r$ of length
  at most }t\}\bigr).
\]
This is computable from $t$. We have $\omega_t\le\omega_{t+1}<\Omega$ and
$\omega_t\to\Omega$. Since $\Omega$ is not dyadic, each bit of $\omega_t$
eventually agrees with the corresponding bit of~$\Omega$.

\begin{lemma}[Silence]\label{lem:stable}
There is a rational $c\in(0,1]$ such that the following holds for all large $q$.
If $w$ is $(h,q)$-universal and $\lambda(w)\le t\le|w|/2$, then $\omega_t$ and
$\omega_{\lfloor|w|/2\rfloor}$ have the same first $\lfloor cq^2\rfloor$ bits.
\end{lemma}

\begin{proof}
Let $c$ be the constant of Lemma~\ref{lem:copy} for $R_\Omega$ and put
$r=\omega_{\lfloor|w|/2\rfloor}$. If $r=0$, then $\omega_t=0$. Otherwise some
record $x$ for $r$ satisfies $2|x|\le|w|$. By Lemma~\ref{lem:copy} there is a
record $x'$ with $|x'|\le\lambda(w)\le t$ for a rational $r'$ whose first
$\lfloor cq^2\rfloor$ bits agree with those of~$r$. Hence
$r'\le\omega_t\le r$, and all three numbers have the same first
$\lfloor cq^2\rfloor$ bits.
\end{proof}

\begin{proposition}[Incompleteness]\label{prop:stop}
If $g\ge1$ and $h\ge2$, then $P_{g,h}\lT Z$.
\end{proposition}

\begin{proof}
On input $(M,n)$ with $q=\sz(M)$ proceed as follows.
\begin{enumerate}[label=\arabic*.]
\item If $q>n$, answer \emph{no}.
\item Find a number $t\ge n$ such that bit $2i$ of $\omega_t$ equals bit $i$ of
$Z$ for all $i$ with $1\le i\le n^2/2$.
\item Search for $w_h(M)$ among the words of length at most $2t$. If it is found
and has longest run $n$, answer \emph{yes}. Otherwise answer \emph{no}.
\end{enumerate}
Step~1 is correct by Lemma~\ref{lem:basic}. In Step~2 such a $t$ exists because
$\omega_t\to\Omega$. A wrong answer in Step~3 means that $w=w_h(M)$ exists,
$\lambda(w)=n$, and $|w|>2t$. Then $\lambda(w)\le t\le|w|/2$. By
Lemma~\ref{lem:stable} the numbers $\omega_t$ and $\omega_{\lfloor|w|/2\rfloor}$
have the same first $\lfloor cq^2\rfloor\le n^2$ bits, provided that $q$ is large.
Hence, for $j=\lfloor cq^2/2\rfloor$, the bits $2,4,\ldots,2j$ of
$\omega_{\lfloor|w|/2\rfloor}$ are the first $j$ bits of~$Z$.

These bits can be computed from $M$ alone. Search for $w=w_h(M)$, and then compute
$\omega_{\lfloor|w|/2\rfloor}$. This needs neither $t$ nor the oracle. With the
code for $M$ from Section~\ref{sec:prelim-automata} we get
\[
  j-O(1)\le\K(\cut Zj)\le O_g(q\log(q+1)).
\]
Since $j$ grows like $q^2$, this bounds $q$ by a constant. Therefore wrong answers occur
only for finitely many machines $M$, and for each of them only at
$n=\lambda(w_h(M))$. A finite table corrects them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(iii)]
Let $g,h\ge2$. The set $P_{g,h}$ is c.e., undecidable and computable from the
incomplete sequence $Z$ by Propositions~\ref{prop:three}, \ref{prop:undec}
and~\ref{prop:stop}, respectively. Hence its degree is intermediate.
\end{proof}

\section{An extra head}\label{sec:extra}

\subsection{How many bits of \texorpdfstring{$\Omega$}{Omega}?}\label{sec:bits}

In Proposition~\ref{prop:stop} we used every second bit of $\Omega$. How many
bits are necessary? For an infinite computable set $I$ of positive integers let
$I_{\le m}:=I\cap\{1,\ldots,m\}$, and recall that $\Oi$ lists the bits of $\Omega$ at the
positions in~$I$. As before, $\rho_k=3\cdot2^k-2k-3$. For example, $\rho_1,\ldots,\rho_4$ are
$1,5,15,37$.

\begin{theorem}[How many bits of $\Omega$]\label{thm:bits}
Let $g,h\ge2$ and let $I$ be an infinite computable set of positive integers.
\begin{enumerate}[label=\textup{(\alph*)},beginpenalty=10000,midpenalty=10000]
\item If $\liminf_{m\to\infty}|I_{\le m}|/\log m>\rho_g/\rho_h$, then
$P_{g,h}\lT\Oi$.
\item If $\liminf_{m\to\infty}|I_{\le m}|/\log m<\rho_g/\rho_h$, then
$P_{g,h}\nlT\Oi$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:heads} from Theorem~\ref{thm:bits}]
Let an extra accepting head stay on $\triangleright$. This changes neither
the size of $M$ nor $L(M)$, and hence not $w_h(M)$. Therefore $P_{g,h}$ is many-one
reducible to $P_{g+1,h}$. The other claims follow from Theorem~\ref{thm:main} if
$g=1$ or $h=1$. For the remaining cases we show for $g,h,g',h'\ge2$ that
\[
  P_{g',h'}\lT P_{g,h}\quad\Longrightarrow\quad
  \frac{\rho_{g'}}{\rho_{h'}}\le\frac{\rho_g}{\rho_h}.
\]
This suffices because $\rho_k$ is strictly increasing in~$k$. Suppose that
$\rho_g/\rho_h<\rho_{g'}/\rho_{h'}$, choose a rational $\theta$ strictly between
these numbers, and let $I=\{\lceil2^{j/\theta}\rceil:j\ge1\}$. Then
$|I_{\le m}|=\theta\log m+O(1)$. Theorem~\ref{thm:bits} gives $P_{g,h}\lT\Oi$ and
$P_{g',h'}\nlT\Oi$. Hence $P_{g',h'}\nlT P_{g,h}$.
\end{proof}

The rest of this section proves Theorem~\ref{thm:bits}. Part~(a) compares the
description length of an accepting machine with the number of bits that the
observers can check. Part~(b) compares the number of accepting machines with the
number of profiles. The same coefficient $\rho_k$ governs both comparisons.

\subsection{One coefficient for both sides}\label{sec:coeff}

During a computation each head passes from the left endmarker~$\atl$ to the
interior, which we denote by~$\ins$, and then to the right endmarker~$\atr$. We call the
heads in the interior the \emph{interior heads}. The \emph{pattern} of the heads records
for each head whether it is on $\atl$, in the interior, or on~$\atr$. A
\emph{phase} is a maximal part of a computation during which the pattern does not
change. Here is a two-head computation in which
both heads enter before one of them leaves.

\begin{center}
\begin{tabular}{@{}lccccc@{\qquad}c@{}}
\toprule
Pattern & $\atl\atl$ & $\ins\atl$ & $\ins\ins$ & $\ins\atr$ & $\atr\atr$ & Total\\
\midrule
Interior heads $k'$ & 0 & 1 & 2 & 1 & 0 & \\
Transitions per state $2^{k'}$ & 1 & 2 & 4 & 2 & 1 &\\
Contribution $2^{k'}-1$ & 0 & 1 & 3 & 1 & 0 & 5\\
\bottomrule
\end{tabular}
\end{center}

\noindent
Why do we subtract one in each phase?

\topic{Describing a computation}
Suppose that we only need to preserve one accepting computation. Consider a phase
with $k'$ interior heads, and number the $j\le q$ states that can be reached in it
in the order of their discovery. We need not write down the targets of the $j-1$
transitions that discover a new state. So among the $2^{k'}j$ transitions at most
$(2^{k'}-1)j+1$ need an explicit target.

\topic{Using the transition table}
Conversely, let the $q$ states count zeros in every phase. This uses the
transitions on the tuple in which all interior heads read $\zero$. At almost
every state, each of the other $2^{k'}-1$ tuples can store a target of its own from
a range of size about $q/\log q$. The endmarkers distinguish the phases, so the
same states serve all of them.

\topic{The coefficient}
The patterns of a computation form a chain in $\{\atl,\ins,\atr\}^k$, ordered by
$\atl<\ins<\atr$ in each coordinate. Insert the skipped patterns to obtain a chain
with $2k+1$ terms in which one head changes at a time. After $\ell$ changes at most
$\min(\ell,2k-\ell)$ heads are interior. All these bounds are attained if all heads enter
before one of them leaves. Hence the largest possible sum of the contributions is
\begin{equation}\label{eq:rho}
  2\sum_{\ell=1}^{k-1}(2^\ell-1)+(2^k-1)=3\cdot2^k-2k-3=\rho_k .
\end{equation}

\begin{lemma}[Describing an accepted word]\label{lem:sublang}
Let $k,q\ge1$. For every $A\in\DFA(k)$ of size at most $q$ and every $x\in L(A)$
there is a decidable language $L$ that satisfies $x\in L\subseteq L(A)$ and has a
self-delimiting description of at most $\rho_kq\log q+O_k(q)$ bits.
\end{lemma}

\begin{proof}
We describe the computation of $A$ on $x$ phase by phase. Consider a phase with
$k'$ interior heads. The other heads are on endmarkers, so only $2^{k'}$ tuples of
letters are possible. Follow all nonhalting transitions on these tuples from the
state in which $A$ enters the phase, even if such a transition could end the
phase. Number the $j\le q$ states that are reached in this graph in breadth-first
order, with a fixed order of the tuples. Then list all $2^{k'}j$ transitions in this
order. For each of them record whether it halts and how, the movements of the
heads, whether it discovers a new state, and otherwise the number of its target.
At most $(2^{k'}-1)j+1$ transitions need a target number of $\lceil\log q\rceil$
bits. Hence this phase takes $(2^{k'}-1)q\log q+O_k(q)$ bits.

Record also the pattern of the phase. If another phase follows, then $A$ leaves this
phase on $x$ by some transition. Record the number of the \emph{target} of this
transition. The target has a number, since we also followed transitions that could
end the phase.

These data define a simulation that we can run on every word. In each phase it starts
in the state with number one and follows the listed transitions. When the pattern of
the heads changes, the target must be the recorded one, and the new pattern must be
that of the next recorded phase. Otherwise the simulation rejects. It accepts if a
listed transition accepts. Let $L$ be the set of all words that this simulation
accepts. The description suffices to decide $L$, again by detecting loops.

The recorded target of a phase is the state with number one of the next phase. Therefore the
simulation follows the computation of $A$ on every word as long as it does not reject,
and on $x$ it accepts. Hence $x\in L\subseteq L(A)$. There are at most $2k+1$ phases.
The sum of their contributions is at most $\rho_kq\log q$ by~\eqref{eq:rho}, and the
remaining information takes $O_k(q)$ bits.
\end{proof}

We use this lemma on both sides. First let $M\in\DFA(g)$ have size $q$, suppose
that $w=w_h(M)$ exists, and apply the lemma to $M$ and $w$. Then $w$ is also the
shortlex-least $(h,q)$-universal word in $L$. So we can compute $w$ and $q$ from a
self-delimiting description of
\begin{equation}\label{eq:Wbound}
  \rho_gq\log q+O_g(q)\quad\text{bits.}
\end{equation}
Second, if $x$ and $y$ belong to the same languages $L$ with such a description
for $k=h$, then $x\equiv_{h,q}y$. Hence there is a computable function $\hF_h$
with
\begin{equation}\label{eq:Fbound}
  F_h(q)\le\hF_h(q)\qquad\text{and}\qquad
  \log\log\hF_h(q)=\rho_hq\log q+O_h(q).
\end{equation}

The next two lemmas provide the corresponding lower bounds. For an integer $p$ put
$d=\lfloor p/\log p\rfloor$ and
\begin{equation}\label{eq:Nk}
  N_k(p):=d^{\,\rho_k(p-2d-2)},\qquad\text{so that}\qquad
  \log N_k(p)=(\rho_k+o(1))\,p\log p .
\end{equation}

\begin{lemma}[Reading a long list]\label{lem:bits}
Fix $k\ge1$, let $p$ be large, and put $N=N_k(p)$. There are words
$Y_\beta\in\Sigma^+$ for $\beta\in\Sigma^N$, computable from $p$ and $\beta$, and
machines $A_1,\ldots,A_N\in\DFA(k)$ of size $p+O_k(1)$ such that
\[
  A_r\text{ accepts }Y_\beta v\iff\beta_r=\one
  \qquad\text{for all }1\le r\le N,\ \beta\in\Sigma^N\text{ and }v\in\Sigma^*,
\]
where $\beta_r$ is the $r$th letter of~$\beta$.
All $Y_\beta$ have the same length and start with $\zero$. Each $Y_\beta$ ends with
the first occurrence of a marker $\zero\one^\Gamma\zero$, where $\Gamma$ depends
only on~$k$.
\end{lemma}

\begin{lemma}[Controlled selections]\label{lem:control}
Let $g\ge2$. There are a number $p_{\min}$ and a computable function $n_{\min}$ such that
the following holds. From an index of a c.e.\ set $E$ of triples of natural numbers we
can compute a constant $c_1$ and, for all $p\ge p_{\min}$ and $1\le i\le N_g(p)$, a machine
$M_{p,i}\in\DFA(g)$ of size exactly $p+c_1$ with
\[
  L(M_{p,i})=\{z_{p,i,n}:(p,i,n)\in E,\ n\ge n_{\min}(p)\}.
\]
The word $z_{p,i,n}$ is computable once $(p,i,n)$ has appeared in the enumeration
of~$E$. It contains every nonempty word of length at most $n-2$, and
$\lambda(z_{p,i,n})=n$.
\end{lemma}

Both lemmas store a list of about $\rho_kp$ numbers in the transition table, each
with about $\log p$ bits. In Lemma~\ref{lem:bits} the stored list is the address
of a bit. In Lemma~\ref{lem:control} it is the name $i$ of the machine. The first
lemma is easier because the observers may rely on the format of $Y_\beta$. An
accepting machine must check the format itself. It does so with two histories.
Appendices~\ref{app:list} and~\ref{app:control} contain the proofs.

Lemma~\ref{lem:control} extends Lemma~\ref{lem:accept}. That lemma provides one
machine for every c.e.\ set. Now we get $2^{(\rho_g+o(1))q\log q}$ machines of the
same size $q$, and one enumeration controls all of them. By~\eqref{eq:Wbound} no
construction can give substantially more machines that select different words.

\subsection{Enough bits}\label{sec:enough}

We first replace the pages of Section~\ref{sec:shortcopy} by the lists of
Lemma~\ref{lem:bits}. Now the observers check all input bits, and the short copy is
exact.

\begin{lemma}[Exact copies]\label{lem:listcopy}
Let $h\ge2$, and let $R$ be a Turing machine that checks that its input has the form
\[
  \one\zero^p\one\,Y_\beta\qquad\text{for some $p$ and some }\beta\in\Sigma^{N_h(p)},
\]
performs some computation, and then either diverges or erases its tape and halts.
There is a constant $c_2$ such that the following holds for all large $p$ and all
$q\ge p+c_2$. Let $U=\one\zero^p\one\,Y_\beta$ be an input on which $R$ halts, and let
$x=UH\ee$ be the \emph{record} of $R$ on $U$, where $H$ is the history of $R$ on~$U$.
If $w$ covers length $b$ at
size $q$ and $2|x|\le b$, then $\zero^{|x|}x\in\Fact(w)$.
\end{lemma}

\begin{proof}
Extend $\zero^{|x|}x$ to length $b$ and let $y\in\Fact(w)$ represent the result. As
in Lemma~\ref{lem:copy} two tests with a fixed number of states show that $y$
starts with $\zero^{|x'|}x'$, where $x'=U'H'\ee$ and $H'$ is the history of $R$ on
$U'$. They recognize the end of $U'$ by the marker of Lemma~\ref{lem:bits}. Another
observer checks with $p+O(1)$ states that $U'$ starts with $\one\zero^p\one\zero$.
Finally we use the machines $A_r$ of Lemma~\ref{lem:bits} for $k=h$. Each head first skips the initial zero
block and the header $\one\zero^p\one$. These observers have size $p+O_h(1)$ and show
that $U'$ contains the same $\beta$ as~$U$. Hence $U'=U$. Since $R$ is deterministic and
the width of a history is fixed, $x'=x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bits}(a)]
The proof follows Proposition~\ref{prop:stop}. Let $R$ be the machine that on input
$\one\zero^p\one Y_\beta$ with $\beta\in\Sigma^{N_h(p)}$ enumerates the halting
inputs of $\Uni$ until the sum of their weights exceeds the dyadic rational
$0.\beta$. Then it erases its tape and halts. Let $c_2$ be the constant of
Lemma~\ref{lem:listcopy} for $R$. For large $p$ and $t\ge0$ let $\omega_{p,t}$ be the
lexicographically largest $\beta\in\Sigma^{N_h(p)}$ such that the record of $R$ on
$\one\zero^p\one Y_\beta$ has length at most $t$. It is undefined if there is no such
$\beta$. The word $\omega_{p,t}$ is computable from $p$ and $t$ and does not decrease in
$t$. Since $\Omega$ is not dyadic, $\omega_{p,t}=\cut\Omega{N_h(p)}$ for all large~$t$.

\emph{Silence.} Let $w$ be $(h,p+c_2)$-universal with
$\lambda(w)\le t\le|w|/2$, and put $t'=\lfloor|w|/2\rfloor$. If $\omega_{p,t'}$ is defined,
then $\omega_{p,t}=\omega_{p,t'}$. Indeed, the record $x$ that belongs to $\omega_{p,t'}$ satisfies
$2|x|\le|w|$. So $\zero^{|x|}x\in\Fact(w)$ by Lemma~\ref{lem:listcopy}, and hence
$|x|\le\lambda(w)\le t$.

\emph{Algorithm.} On input $(M,n)$ put $q=\sz(M)$ and $p=q-c_2$. If $q>n$, answer
\emph{no}. If $p$ is too small for Lemma~\ref{lem:listcopy}, use a finite table.
Otherwise put $N=N_h(p)$ and find a number $t\ge n$ such that $\omega_{p,t}$ is defined
and agrees with $\Omega$ at all positions in $I_{\le N}$. The oracle $\Oi$ provides these bits.
Search for $w_h(M)$ among the words of length at most $2t$. Answer \emph{yes} if it is
found and has longest run $n$, and \emph{no} otherwise.

\emph{Errors.} A wrong answer means that $w=w_h(M)$ exists, $\lambda(w)=n$, and
$|w|>2t$. Put $t'=\lfloor|w|/2\rfloor$. Then $\lambda(w)\le t\le|w|/2$, and
$\omega_{p,t'}$ is defined. By the silence property it equals $\omega_{p,t}$. So we can
read off the first $|I_{\le N}|$ bits of $\Oi$ from this word. We can compute the word from the
description~\eqref{eq:Wbound} of $w$ and $q$, without $t$ and without the oracle. Since
$\Oi$ is random,
\[
  |I_{\le N}|-O(1)\le\rho_gq\log q+O_g(q).
\]
On the other hand, the hypothesis gives an $\eta>0$ with
$|I_{\le m}|\ge(\rho_g/\rho_h+\eta)\log m$ for all large $m$. By~\eqref{eq:Nk} the left
side is at least $(\rho_g+\eta\rho_h-o(1))\,q\log q$. Hence $q$ is bounded. Wrong
answers therefore occur only for finitely many machines $M$, and for each of them only
at one $n$. A finite table corrects them.
\end{proof}

\subsection{Too few bits}\label{sec:toofew}

\begin{proof}[Proof of Theorem~\ref{thm:bits}(b)]
Put $P=P_{g,h}$. We show that $\Phi_e^{\Oi}\ne P$ for every~$e$. There is one strategy
for each $e$, and the strategies do not interfere. The strategy for $e$ chooses an
instance $(M,n)$ that it can still turn into a \emph{yes}-instance. It watches the set of
oracles for which $\Phi_e$ answers \emph{no} on this instance. As long as this set is
small, the strategy pushes $\Omega$ to the right, past all reals that provide such an
oracle. Once the set is large, the strategy makes $(M,n)$ a \emph{yes}-instance and
thereby refutes all oracles in it. This cannot happen often.

\topic{Oracles and reals}
For $x\in[0,1)$ take the binary expansion with infinitely many zeros, and let
$x_I$ list its bits at the positions in~$I$. Thus $\Omega_I$ is the sequence $x_I$ for
$x=\Omega$. A set of infinite bit sequences is \emph{clopen} if, for some~$j$, the first $j$
bits of a sequence decide whether it belongs to the set. Write $\mu$ for the
uniform measure on infinite bit sequences and for the length on $[0,1)$. Let $\Omega[s]$ be the sum of the weights $2^{-|\pi|}$ over all
$\pi$ with $|\pi|\le s$ on which $\Uni$ halts within $s$ steps. Then
$\Omega[0]\le\Omega[1]\le\cdots$ is a computable sequence of dyadic rationals with
limit~$\Omega$.

\topic{Set-up}
We enumerate a set $E$ of triples, and we define a prefix-free machine $\Vni$ by requesting
programs of prescribed weights. We ignore every request that would raise the total weight
above one. The construction uses an index of $E$ and an index of $\Vni$ as parameters. For
every choice of them it defines a c.e.\ set and, by the Kraft--Chaitin
theorem~\cite[Theorem~2.2.17]{Nies}, a prefix-free machine. So by the recursion theorem we
may assume that they are indices of the set $E$ and the machine $\Vni$ that we construct. We
will see that no request is ignored for this choice. From the index of $E$ we get the constant
$c_1$ and the machines $M_{p,i}$ of
Lemma~\ref{lem:control}. From the index of $\Vni$ we get a constant $\kappa$ such
that the following holds. If programs of total weight $2^\kappa\Delta$ enter $\dom(\Vni)$ at
stage~$s$, then $\Omega[s']\ge\Omega[s]+\Delta$ for some $s'>s$. Recall $\hF_h$
from~\eqref{eq:Fbound}. For each $e$ put $\kappa_e:=\kappa+e+3$ and compute numbers
$m_e$ and $p_e$ such that $r_e:=|I_{\le m_e}|+\kappa_e$ satisfies
\begin{equation}\label{eq:param}
  2^{r_e}<N_g(p_e)\qquad\text{and}\qquad
  2^{r_e}+\hF_h(p_e+c_1)<2^{m_e-1}.
\end{equation}
We take $p_e\ge p_{\min}$ strictly increasing in $e$, so that different strategies use
different machines.

\topic{Why such parameters exist}
By hypothesis there is an $\eta>0$ with
$|I_{\le m}|\le(\rho_g/\rho_h-\eta)\log m$ for infinitely many~$m$. For such $m$ let $p$
be least with $N_g(p)>2^{|I_{\le m}|+\kappa_e}$. Since $|I_{\le m}|\to\infty$, we have
$p\to\infty$ and $p\log p=(1/\rho_g+o(1))\,|I_{\le m}|$ by~\eqref{eq:Nk}. So
\[
  \log\log\hF_h(p+c_1)=(\rho_h+o(1))\,p\log p
  \le\Bigl(1-\frac{\eta\rho_h}{\rho_g}+o(1)\Bigr)\log m .
\]
Thus $\log\hF_h(p+c_1)$ is at most a power of $m$ with an exponent below one. Also
$2^{|I_{\le m}|+\kappa_e}$ is at most a fixed power of~$m$. Hence~\eqref{eq:param} holds for
$m_e=m$ and $p_e=p$ if $m$ is large.

\topic{The strategy for $e$}
It works in rounds. It keeps a clopen set $\cS$ of refuted oracles and an index~$i$. At
the beginning $\cS=\emptyset$ and $i=1$. A round starts with the choice of a number $n$
that is at least $n_{\min}(p_e)$ and larger than $|z|+2$ for every word $z=z_{p_e,i',n'}$
that the strategy has used before. Put $M=M_{p_e,i}$ and
\[
  \cG:=\{X\notin\cS:\Phi_e^X(M,n)=0\},
\]
where the output $0$ means \emph{no}. Let $\cG_s$ be the clopen part of $\cG$ that is
found within $s$ steps, and let
$\cX_s:=\{x\in[0,1):x_I\in\cG_s\}$. This is a finite union of dyadic intervals.
\begin{itemize}
\item \emph{Push.} While $\mu(\cG_s)<2^{-r_e}$, act as follows whenever
$\Omega[s]\in\cX_s$. Let $[u,v)$ be the longest interval with
$\Omega[s]\in[u,v)\subseteq\cX_s$. Request programs of total weight
$2^\kappa(v-\Omega[s])$ for $\Vni$ and wait until the approximation of $\Omega$
has reached~$v$.
\item \emph{Attack.} Once $\mu(\cG_s)\ge2^{-r_e}$, enumerate $(p_e,i,n)$ into $E$ and
compute $z=z_{p_e,i,n}$. If $z$ is $(h,p_e+c_1)$-universal, the attack
\emph{succeeds}, and we add $\cG_s$ to $\cS$ and increase $i$ by one. Otherwise it
\emph{fails}. In both cases start a new round.
\end{itemize}

\begin{center}
\begin{tikzpicture}[x=11cm,y=1cm,>=Latex,font=\small]
  \draw[thick] (0,0) -- (1,0);
  \draw[thick] (0,-.1) -- (0,.1) node[left=5pt,yshift=-3pt] {$0$};
  \draw[thick] (1,-.1) -- (1,.1) node[right=5pt,yshift=-3pt] {$1$};
  \foreach \l/\r in {.07/.12,.27/.38,.43/.45,.60/.68,.84/.87}
    \draw[draw=brick,fill=lightbrick] (\l,-.12) rectangle (\r,.12);
  \fill[sea] (.30,0) circle (2pt);
  \node[sea] at (.30,-.38) {$\Omega[s]$};
  \node at (.38,-.38) {$v$};
  \draw[->,very thick,sea] (.30,.30) -- (.38,.30) node[midway,above] {push};
  \node[brick] at (.64,.36) {$\cX_s$};
\end{tikzpicture}
\end{center}

\topic{A successful attack refutes $\cG_s$}
When an attack with $M=M_{p_e,i}$ succeeds, $z$ is the first universal word that $M$
accepts, since the earlier attacks with the same $i$ have failed. No further word enters
$L(M)$, because the strategy never uses this $i$ again. Therefore $w_h(M)=z$ and
$\lambda(z)=n$. Hence $(M,n)\in P$, while $\Phi_e^X(M,n)=0$ for all $X\in\cG_s$. It
follows that $\Phi_e^X\ne P$ for all $X\in\cS$ at any time.

\topic{There are few rounds}
The sets that are added to $\cS$ are disjoint and have measure at least $2^{-r_e}$. So at
most $2^{r_e}$ attacks succeed, and the indices $i\le N_g(p_e)$ suffice. If an attack
fails, then some word of length $|z|$ has a profile that no factor of $z$ realizes. Since $z$
contains all nonempty words of length at most $n-2$, a shortest word with this profile
has length at least $n-1$ and at most $|z|$. By the choice of the numbers $n$ these ranges are disjoint
for different failures. Hence the profiles are different, and at most
$F_h(p_e+c_1)\le\hF_h(p_e+c_1)$ attacks fail. At most one round, the last one, contains no
attack.
By~\eqref{eq:param} the number of rounds is therefore at most
$2^{r_e}+\hF_h(p_e+c_1)+1\le2^{m_e-1}$.

\topic{The pushes are cheap}
We also call the interval $[\Omega[s],v)$ a push. The pushes of one round are disjoint. Let $C$
be the smallest interval
that contains them. Any finitely many of them lie in a common set $\cX_s$ with
$\mu(\cG_s)<2^{-r_e}$. Let $B$ be a dyadic interval of length $2^{-m_e}$. All $x\in B$
agree in their first $m_e$ bits, and hence all $x_I$ agree in their first $|I_{\le m_e}|$ bits.
The remaining bits of $x_I$ are uniformly distributed for $x\in B$. Therefore
\[
  \mu(\cX_s\cap B)\le2^{-m_e}\cdot2^{|I_{\le m_e}|}\mu(\cG_s)<2^{-m_e-\kappa_e}.
\]
At most $2^{m_e}\mu(C)+2$ such intervals $B$ meet $C$. Hence the pushes of this round have
total length at most $2^{-\kappa_e}(\mu(C)+2^{1-m_e})$. The intervals $C$ of different rounds
do not overlap, because the approximation of $\Omega$ only grows. Summing over at most
$2^{m_e-1}$ rounds, we see that all pushes of the strategy have total length at most
$2^{1-\kappa_e}$. Thus the strategy requests programs of total weight at most
$2^{\kappa+1-\kappa_e}=2^{-e-2}$. These bounds do not depend on the other strategies. The sum
over all $e$ is less than one, so no request is ignored.

\topic{The strategy succeeds}
Suppose that $\Phi_e^{\Oi}=P$. There are finitely many rounds for $e$. Consider the last
one, with the machine $M$ and the number $n$. All attacks with $M$ have failed, so $w_h(M)$ does not exist and
$(M,n)\notin P$. Hence $\Phi_e^{\Oi}(M,n)=0$. We also have $\Oi\notin\cS$, since no oracle
in $\cS$ computes $P$ via~$\Phi_e$. So $\Oi\in\cG$, and $\Oi\in\cG_s$ for all large~$s$.
Since $\Omega$ is not dyadic, there is a dyadic interval $B_0$ with $\Omega\in B_0$ and
$B_0\subseteq\cX_s$ for all large $s$. For all large $s$ we also have $\Omega[s]\in B_0$. The
round never attacks, so $\mu(\cG_s)<2^{-r_e}$ for all $s$. Therefore the strategy
eventually pushes $\Omega$ to the right end of $B_0$ or beyond, a contradiction.
\end{proof}

\section{Covering every length}\label{sec:alllen}

A universal word $w$ only has to cover its own length. So the observers can force
it to contain a copy of a computation only if the record fits into half of~$w$. If $w$
must cover every length, this restriction disappears. The observers can then force the
whole running time of a given program into the longest run of~$w$, whatever the number
of accepting heads.

\begin{proof}[Proof of Theorem~\ref{thm:length}]
\emph{One observing head.} By Lemma~\ref{lem:oneobs} we can compute all profiles of
nonempty words at a given size. Hence we can decide whether a word covers every length, and
$P^\infty_{g,1}$ is c.e. If $g=1$, then Proposition~\ref{prop:oneacc} tells us whether
$w_1^\infty(M)$ exists, and if it does, we find it by search. Thus $P^\infty_{1,1}$ is
decidable. If $g\ge2$, then the reduction in the proof of Theorem~\ref{thm:main}(ii) also
shows that $P^\infty_{g,1}$ is c.e.-complete, since the word $z_n$ in that proof covers
every length.

\emph{Upper bound for $h\ge2$.} We decide $P^\infty_{g,h}$ with the halting problem as
oracle. Let $(M,n)$ be given and put $q=\sz(M)$. For each of the finitely many sets of
observers, ask the oracle whether it is the profile of some nonempty word. A word covers
every length at size $q$ if and only if its factors realize all profiles found in this way.
This is now a decidable property of words. Ask whether some word in $L(M)$ has it. If so, find the first one by search and compare its longest run
with~$n$.

\emph{Lower bound for $h\ge2$.} We decide the halting problem with oracle
$P^\infty_{g,h}$. Given a program $e$, let $R_e$ be the record machine that checks that
its page is empty, simulates $e$ with at least one step per simulated step, and erases its
tape when $e$ halts. Compute a number $q_e$ such that the tests~(i) and~(ii) in the proof
of Lemma~\ref{lem:copy} for $R_e$ are observers of size at most $q_e$. Let $M\in\DFA(g)$
have exactly $q_e$ states and accept every nonempty word. Then $w=w_h^\infty(M)$ exists.
We ask the oracle about $(M,1),(M,2),\ldots$ until we find $n=\lambda(w)$. We claim that
$e$ halts if and only if it halts within $n$ steps.

Suppose that $e$ halts, and let $x$ be the record of $R_e$. The word $w$ covers length
$2|x|$, so some factor $y$ of $w$ represents $\zero^{|x|}x$. By the two tests $y$ starts
with $\zero^{|x'|}x'$ for a record $x'$ of $R_e$. The history in $x'$ contains the
complete simulation, so $e$ halts within $|x'|\le\lambda(w)=n$ steps.
\end{proof}

For $h\ge2$ every infinite subset of $P^\infty_{g,h}$ computes the halting problem in the
same way. Such a subset contains pairs $(M,n)$ with arbitrarily large $\sz(M)$, and if
$\sz(M)\ge q_e$, then $n$ bounds the running time of~$e$. Hence $P^\infty_{g,h}$ has no
infinite c.e.\ subset, whereas $P_{g,h}$ is c.e.

\bibliographystyle{plain}
\bibliography{bib}

\appendix

\section{Reading a long list}\label{app:list}

We prove Lemma~\ref{lem:bits}. The addresses introduced here are also used in
Appendix~\ref{app:control}. Let $p$ be large, and recall that $d=\lfloor p/\log p\rfloor$.
Put $J=\{2d+2,2d+3,\ldots,p-1\}$, so $|J|=p-2d-2$.

\subsection{Testing an address with shared states}\label{app:address}

Suppose that $k'$ heads advance together by one cell per step. We regard the segments
that they read as $k'$ parallel \emph{tracks}. Each step reads a \emph{column}
$\sigma\in\Sigma^{k'}$. Write $\colz=(\zero,\ldots,\zero)$, $\colo=(\one,\ldots,\one)$ and
$\cole=(\one,\zero,\ldots,\zero)$. A \emph{$k'$-track address} $\alpha$ assigns a digit
$\alpha(j,\sigma)\in\{1,\ldots,d\}$ to every pair $(j,\sigma)$ with $j\in J$ and
$\sigma\ne\colz$. Thus there are $d^{(2^{k'}-1)|J|}$ such addresses.

The \emph{tag} of $\alpha$ contains one block for every pair $(j,\sigma)$, in a fixed
order. With $m=\alpha(j,\sigma)$ this block is the sequence of columns
\[
 \colz^j\,\sigma\,\colz^{d+1-m}\,\cole\,\colz^m\,\cole\,\colz .
\]
It has three parts. On $\colz^j\,\sigma$ the test below jumps to the stored digit. At the
end of $\colz^{d+1-m}\,\cole$ it checks that it is in state $d+1$. The last part
$\colz^m\,\cole\,\colz$ makes the length of the block independent of~$m$. After the
blocks the tag ends with the terminator $\colo^\tau\,\colz$ for a fixed
$\tau\ge3$. A block has length $j+d+5$, whatever $m$ is. Only the position of the first
column $\cole$, the \emph{check column}, depends on~$m$. This column is zero on all
tracks except Track~1. Hence only Track~1 of a tag depends on the address. The tag has
length $O_{k'}(p^2)$.

To test a tag against a stored address $\alpha$ we use \emph{counting states}
$0,1,\ldots,p$, which all phases will share, and a constant number of \emph{private
states}, which belong to a single phase. The test starts in state~$0$ and
advances all $k'$ heads in every step. It rejects in all cases that are not listed.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
State & Column & Action\\
\midrule
$s<p$ & $\colz$ & Go to $s+1$.\\
$j\in J$ & $\sigma\ne\colz$ & Go to $\alpha(j,\sigma)$.\\
$d+1$ & $\cole$ & Check $\colz^+\,\cole\,\colz$ in private states, then go to $0$.\\
$0$ & $\colo$ & Check $\colo^{\tau-1}\,\colz$ in private states, then succeed.\\
\bottomrule
\end{tabular}
\end{center}

\noindent
When the test of $\alpha$ reaches the check column for $(j,\sigma)$ in the tag of an address
$\alpha'$, its state is
\[
  d+1+\alpha(j,\sigma)-\alpha'(j,\sigma)\in\{2,\ldots,2d\}.
\]
This number is neither $0$ nor in $J$. So the test continues if the two digits agree,
and it rejects otherwise. Hence it succeeds if and only if $\alpha'=\alpha$, and the
counter never reaches $p$.

We also need a property of successful tests on arbitrary columns. In the part before
the terminator no two consecutive columns are nonzero. Indeed, a jump leads to one of the
states $1,\ldots,d$, which allow only $\colz$, and the private check prescribes $\colz$ after each
column~$\cole$. The terminator starts in state~$0$, so the column before it, if any,
is~$\colz$. Hence every track ends with $\one^\tau\zero$, and all ones before this
terminator are isolated.

\topic{Several phases}
Let $k$ heads enter the input one after the other, and let them leave it again one after
the other once all of them are in the interior. This gives $2k-1$ phases with at least one interior
head. Phase $\ell$ has $k_\ell=\min(\ell,2k-\ell)$ interior heads, and different phases have
different patterns. Therefore one transition table can store an address $\alpha_\ell$ for
each phase~$\ell$ and use the same counting states $0,\ldots,p$ in all phases.
By~\eqref{eq:rho} the number of tuples $(\alpha_1,\ldots,\alpha_{2k-1})$ is
\[
  \prod_{\ell=1}^{2k-1}d^{(2^{k_\ell}-1)|J|}=d^{\,\rho_k|J|}=N_k(p).
\]

\subsection{The list}\label{app:bits}

\begin{proof}[Proof of Lemma~\ref{lem:bits}]
Head~1 stays in the interior during all $2k-1$ phases. Heads $2,\ldots,k$ enter in this order in
phases $2,\ldots,k$ and leave in the order $k,\ldots,2$ before phases
$k+1,\ldots,2k-1$. In each phase we call the interior heads other than Head~1 the
\emph{helpers}. We index the bits of $\beta$ by the $N$ tuples
$(\alpha_1,\ldots,\alpha_{2k-1})$ in lexicographic order.

\emph{The word $Y_\beta$.} It consists of auxiliary words, which we describe below, and the
\emph{main list}. The main list is nested and has $2k-1$ levels. A list at level
$\ell$ has one entry for each address $\alpha'$ of phase~$\ell$, namely
\[
 \underbrace{\text{Track 1 of the tag of }\alpha'}_{\text{address}}
 \quad
 \underbrace{\text{list at level }\ell+1\text{, or one bit of }\beta\text{ if }\ell=2k-1}
 _{\text{content}}
 \quad
 \underbrace{\zero\one^{\gamma_\ell}\zero}_{\text{end-of-entry marker}} .
\]
Here $\gamma_1,\ldots,\gamma_{2k-1}>\tau$ are distinct constants. All offsets in these lists are
independent of~$\beta$.

For each phase $\ell$ and each of its $k_\ell-1$ helpers there is one auxiliary word that is as
long as a list at level~$\ell$. At the offset of each entry it contains the track of this
helper for the tag of this entry. All other letters are~$\zero$. The same word serves for
all lists at level~$\ell$. We put the auxiliary words in the order of the phases before the main
list. Each of them, and also the main list, is preceded by a marker $\zero\one^\gamma\zero$ with its
own constant~$\gamma$, which is larger than all $\gamma_\ell$. The main list is followed by the
marker $\zero\one^\Gamma\zero$ with a constant $\Gamma$ larger than all others. This defines $Y_\beta$. It
starts with $\zero$, and its length does not depend on~$\beta$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=.92cm,font=\small,>=Latex]
\node[anchor=east] at (-.12,1.54) {Head 2};
\node[anchor=east] at (-.12,.32) {Head 1};
\foreach \x in {0,5.15}{
 \draw[draw=ink,fill=mist] (\x,1.25) rectangle ++(1.65,.58)
 node[midway] {Track 2};
 \draw[draw=ink] (\x+1.65,1.25) rectangle ++(3.5,.58)
 node[midway] {zeros};
 \draw[draw=ink,fill=lightbrick] (\x,.03) rectangle ++(1.65,.58)
 node[midway] {Track 1};
 \draw[draw=ink] (\x+1.65,.03) rectangle ++(2.47,.58)
 node[midway] {level 3 list};
 \draw[draw=ink,fill=black!5] (\x+4.12,.03) rectangle ++(1.03,.58)
 node[midway] {end};
}
\draw[->,very thick,sea] (.05,1.02) -- (5.10,1.02) node[midway,below] {\scriptsize skip after a mismatch};
\draw[->,very thick,brick] (5.20,.82) -- (6.75,.82) node[midway,above] {\scriptsize match};
\end{tikzpicture}
\caption{Two consecutive entries at level 2 for $k=2$. Head 2 reads the auxiliary word.
Head 1 can be in any copy of the level 2 list. After a match it stops at the selected
sublist.}\label{fig:tracks}
\end{figure}

\emph{The machine $A_r$.} It stores the tuple $(\alpha_1,\ldots,\alpha_{2k-1})$ with
index~$r$. First Head~1 searches for the marker of the main list. In each phase~$\ell$ it starts at
the beginning of a list at level~$\ell$, and each helper searches for the marker of its auxiliary
word. Then the machine runs the test for $\alpha_\ell$ on the first entry. If the entry
belongs to another address, the test finds a mismatch at a check column. In this case all
interior heads advance together until Head~1 has passed the next end-of-entry marker
$\zero\one^{\gamma_\ell}\zero$ of level~$\ell$. Now all of them are at the next entry
(Figure~\ref{fig:tracks}), and the test starts again. At the entry for $\alpha_\ell$ the test
succeeds. Then Head~1 is at the content of this entry. It waits there while the next head
enters or leaves and the helpers move to their auxiliary words for phase $\ell+1$. They only
move forward, because these words are ordered by phases. After the last phase Head~1 is at the
bit $\beta_r$, and the machine accepts if this bit is~$\one$. The searches, the changes of phase
and the last step need $O_k(1)$ private states. Hence $A_r$ has $p+O_k(1)$ states, and its answer
does not depend on letters after~$Y_\beta$.
\end{proof}

\section{Machines whose selections we control}\label{app:control}

We prove Lemma~\ref{lem:control}. Fix $g\ge2$ and an index of the c.e.\ set $E$ of triples.
Let $p_{\min}\ge1$ be so large that the set $J$ of Appendix~\ref{app:list} is nonempty for all
$p\ge p_{\min}$, and let $p\ge p_{\min}$. The counting states $0,\ldots,p$ of $M_{p,i}$ store the $i$th tuple of addresses from
Section~\ref{app:address} for $k=g$ in lexicographic order. The input proposes a
triple $(p',i',n)$ and contains the corresponding tags. The machine compares $p'$ with $p$ by
means of a header, and it compares $i'$ with the stored $i$ by testing the tags. It cannot rely on the format of its input, so two histories verify it. We arrange the
fields so that each head only has to move forward.

\topic{Heads and phases}
We call the heads the \emph{front head}, the $g-2$ \emph{helpers} and the \emph{back head}. They
enter in this order, one in each of the phases $1,\ldots,g$. They leave in the same order, one
before each of the phases $g+1,\ldots,2g-1$. Thus all heads are interior in phase~$g$, and only the
back head is interior in phase $2g-1$. Recall that only Track~1 of a tag depends on the address. We
assign it to the front head in phases $1,\ldots,g$ and to the back head in phases
$g+1,\ldots,2g-1$.

Different phases share \emph{only} the counting states. All other states are private to one
operation in one phase, and they reject if the pattern of the heads is not the expected one. The
tags for phase $\ell$ have the terminator $\colo^{\tau_\ell}\,\colz$ with $\tau_\ell:=8+\ell$.

\topic{Fields}
Let $(p',i',n)\in E$ be a triple with $p'\ge p_{\min}$, $1\le i'\le N_g(p')$ and $n\ge n_{\min}(p')$, where
$n_{\min}$ is a computable function that depends only on $g$ and is chosen below. The word for this
triple is
\begin{equation}\label{eq:layout}
  U\;H\;\Tb\;D\;\Tf\;D\;H'\;V .
\end{equation}
The machine $M_{p,i}$ will accept exactly the words of this form with $p'=p$ and $i'=i$. All
tags in~\eqref{eq:layout} belong to the tuple of addresses with number $i'$ for the parameter $p'$.
The field $D=\langle p',i',n\rangle$ is the coded triple, followed by a coded terminator. The words $\Tb$ and $\Tf$ are
the tracks of the back head and the front head in the tag for phase~$g$. The other fields are as
follows. All exponents $\gamma$ and $\Gamma$ are constants that depend only on~$g$.
\begin{itemize}
\item The field $U$ starts with the header $\zero^{p'}\mathtt{110}$. Then it contains all tracks for
phases $1,\ldots,g-1$ in the order of the phases, and the tracks of the helpers for phase~$g$. Each
track is preceded by a marker $\zero\one^\gamma\zero$ of its own with $\gamma>\tau_{2g-1}$. Finally
$U$ contains $D$ and the marker $\zero\one^\Gamma\zero$, where $\Gamma$ is larger than all these~$\gamma$.
\item The field $V$ is $W\zero^n\one\,u_n$ with $u_n$ as in the proof of Lemma~\ref{lem:accept}. The
word $W$ contains all tracks for phases $g+1,\ldots,2g-1$ in the order of the phases, each preceded by
a marker $\zero\one^\gamma\zero$ of its own with $\gamma>\Gamma$. It ends with an additional letter~$\one$.
\item The field $H$ is the history of a Turing machine $R$ on $U$ with output $\Tb D$. This machine reads
$(p',i',n)$ from the field $D$ of its input. It checks that $p'\ge p_{\min}$ and $1\le i'\le N_g(p')$, and that
the header and all tracks in $U$ are the correct ones for this triple.
\item The field $H'$ is the history of a Turing machine $R'$ on $\Tf D$ with output~$V$. This machine also
reads $(p',i',n)$ from $D$. It checks that $\Tf$ is the correct track for this triple and that
$n\ge n_{\min}(p')$. Then it waits until the triple appears in the enumeration of $E$, and it outputs~$V$.
\end{itemize}
Both Turing machines diverge if a check fails. They do not know $p$ and $i$, since they only see the triple in
their input. The end of $U$ is given by the first marker
$\zero\one^\Gamma\zero$. The end of $\Tf D$ is given by the first run $\one^{\tau_g}$, followed by $\zero$
and a coded triple.

\topic{Phases $1,\ldots,g-1$}
First the front head checks the header. It requires an initial $\zero$ and then enters the counting
state~$1$. In phase~1 the state $p$ has one additional transition. If it reads $\one$, private states
check the remaining $\mathtt{10}$ of the header, and then the front head searches for the marker of its
first track. Suppose that the input starts with $\zero^{p'}\mathtt{110}$ and $p'\ge1$. The front head gets
past this prefix only if $p'=p$. A longer zero block overflows the counter. After a shorter one the
counter is in a state from $1$ to $p-1$, and no such state allows two consecutive ones. By
Section~\ref{app:address} the counter never reaches $p$ on a correct tag, so the additional transition
does no harm.

In phase $\ell<g$ the interior heads move to their tracks for this phase, guided by the markers, and run the
test with the stored address. After phase $g-1$ the helpers move to their tracks for phase~$g$, and the
front head moves to the cell after the marker $\zero\one^\Gamma\zero$. All other searches in these phases
reject if they meet this marker. The tests cannot cross it either, since they never pass more than
$\tau_{g-1}<\Gamma$ consecutive ones. Hence the front head is now right after the \emph{first} marker
$\zero\one^\Gamma\zero$, and the helpers are before it. No head can have reached $\triangleleft$. Otherwise
both endmarkers would occur in the pattern, since the back head is still on $\triangleright$. The
counting states and the private states reject on such patterns.

\topic{Phase $g$}
Now the back head enters. Table~\ref{tab:swap} shows the four operations of this phase. The helpers move
only during the test.

\begin{table}[tbp]
\centering
\small
\begin{tikzpicture}[x=1.07cm,y=0.95cm,>=Latex,font=\footnotesize]
  \draw[thick] (0,0) rectangle (1.4,0.6) node[midway] {$U$};
  \draw[thick] (1.4,0) rectangle (2.8,0.6) node[midway] {$H$};
  \draw[thick] (2.8,0) rectangle (4.2,0.6) node[midway] {$\Tb$};
  \draw[thick,fill=mist] (4.2,0) rectangle (5.3,0.6) node[midway] {$D$};
  \draw[thick] (5.3,0) rectangle (6.7,0.6) node[midway] {$\Tf$};
  \draw[thick,fill=mist] (6.7,0) rectangle (7.8,0.6) node[midway] {$D$};
  \draw[thick] (7.8,0) rectangle (9.2,0.6) node[midway] {$H'$};
  \draw[thick] (9.2,0) rectangle (10.8,0.6) node[midway] {$V$};

  \node[anchor=east,sea] at (-0.1,1.15) {Front head};
  \draw[->,sea,thick] (1.45,0.65) to[out=35,in=145] node[midway,above] {\scriptsize verify $UH\Tb D$} (5.28,0.65);
  \draw[->,sea,thick] (5.32,0.65) to[out=35,in=145] node[midway,above] {\scriptsize test} (6.68,0.65);
  \draw[->,sea,thick] (6.72,0.65) to[out=35,in=145] node[midway,above] {\scriptsize compare $D$} (7.78,0.65);
  \draw[->,sea,thick] (7.82,0.65) to[out=30,in=150] node[midway,above] {\scriptsize verify $\Tf DH'V$} (10.8,0.65);

  \node[anchor=east,brick] at (-0.1,-0.55) {Back head};
  \draw[->,brick,thick] (0.02,-0.05) to[out=-30,in=-150] node[midway,below] {\scriptsize verify $UH\Tb D$} (2.78,-0.05);
  \draw[->,brick,thick] (2.82,-0.05) to[out=-35,in=-145] node[midway,below] {\scriptsize test} (4.18,-0.05);
  \draw[->,brick,thick] (4.22,-0.05) to[out=-35,in=-145] node[midway,below] {\scriptsize compare $D$} (5.28,-0.05);
  \draw[->,brick,thick] (5.32,-0.05) to[out=-30,in=-150] node[midway,below] {\scriptsize verify $\Tf DH'V$} (9.18,-0.05);
\end{tikzpicture}

\par\medskip
\begin{tabular}{@{}lll@{}}
\toprule
After this operation & the back head is at & and the front head is at \\
\midrule
Entry of the back head & $U$ & $H$ \\
1. Verification of $UH\Tb D$ & $\Tb$ & $\Tf$ \\
2. Test on $\Tf$, the helpers' tracks and $\Tb$ & the first $D$ & the second $D$ \\
3. Comparison of the two copies of $D$ & $\Tf$ & $H'$ \\
4. Verification of $\Tf DH'V$ & $V$ & $\triangleleft$ \\
\bottomrule
\end{tabular}

\caption{Phase $g$. Each arrow shows the motion of one head during one operation. In the table a field
stands for its first cell.}
\label{tab:swap}
\end{table}

\begin{enumerate}
\item Apply Lemma~\ref{lem:check} to $R$ and $UH\Tb D$. The back head is Head~1 and the front head is
Head~2. Success shows that $U$ and $\Tb$ are correct for the triple $(p',i',n)$ in $D$. In particular,
$p'\ge p_{\min}\ge1$, and the input starts with the header $\zero^{p'}\mathtt{110}$. The front head got past
this header, and hence $p'=p$. The heads have therefore read correct tags in phases $1,\ldots,g-1$, and the helpers are at correct tracks for
phase~$g$.
\item Run the test for phase $g$. The front head reads $\Tf$, which has not been verified yet. The track
$\Tb$ is correct, so its ones are isolated except for the final $\one^{\tau_g}\zero$. A successful test
therefore reads its terminator exactly at the end of $\Tb$. It follows that the ones in $\Tf$ are isolated
except for a final $\one^{\tau_g}\zero$.

Could the front head reach $\triangleleft$ before the test ends? If the machine is then in a private state, it
rejects. If it is in a counting state, the test continues with the stored address for phase $g+1$, but it cannot
succeed. To succeed it would have to read a terminator, which contains consecutive ones, and the only
consecutive ones in $\Tb$ are those of its final run $\one^{\tau_g}$. This run cannot be read: counting states
reject a second consecutive one after a jump, the terminator check for phase $g$ rejects once the front head is
on $\triangleleft$, and the terminator check for phase $g+1$ expects $\tau_{g+1}>\tau_g$ ones.
\item Compare the two copies of $D$ up to the terminator.
\item Apply Lemma~\ref{lem:check} to $R'$ and $\Tf DH'V$, again with the back head as Head~1. Then require
$\triangleleft$ under the front head. Success shows that $\Tf$ and $V$ are correct for the triple
$(p,i',n)$, that $n\ge n_{\min}(p)$, and that $(p,i',n)\in E$.
\end{enumerate}

\topic{Phases $g+1,\ldots,2g-1$}
The front head stays on $\triangleleft$. The back head is at the beginning of $V=W\zero^n\one u_n$, and the
helpers are in $U$, right after their tracks for phase~$g$. In each of these phases the interior heads move to
their tracks in $W$ and run the test. They find the markers in $W$ because these have more ones than all
earlier runs. After the test the next helper moves to $\triangleleft$. If all tests succeed, the machine
accepts.

\topic{Conclusion}
If the machine accepts, then the input is the word~\eqref{eq:layout} for a triple $(p',i',n)$ as above
with $p'=p$, and all tests have read correct tags for this triple. Hence $i'=i$. Conversely, the machine
accepts the word~\eqref{eq:layout} for every such triple with $p'=p$ and $i'=i$. This word is $z_{p,i,n}$. It is computable once
$(p,i,n)$ has appeared in $E$, and it contains every nonempty word of length at most $n-2$ because $u_n$
does. In all fields before $\zero^n$ the runs have length $O_g(p^2)$, since coded text has no run longer than
four and the tracks have length $O_g(p^2)$. We choose $n_{\min}(p)\ge5$ larger than this bound. The block $\zero^n$ is
preceded and followed by~$\one$, and $\lambda(\one u_n)<n$. Therefore $\lambda(z_{p,i,n})=n$.

The machine has the $p+1$ counting states and a number of private states that depends only on $g$, $R$ and
$R'$. The machine $R$ depends only on $g$, and $R'$ also on the index of~$E$. So we can compute a constant
$c_1$ and pad all machines $M_{p,i}$ to size exactly $p+c_1$. This proves Lemma~\ref{lem:control}. \qed

\end{document}